\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{0e9bfd838286a24f8b8ffa2be15f379dbb272a70512fb4f9e21b07f25f96aac3}
\newcommand{\revB}{bc4c7e4ff297c73a7bf83d505251cf3be865430c74fbb9df1ba962147a5aa9c3}

\newcommand{\N}{\mathbb N}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\monus}{\mathbin{\dot{-}}}
\newcommand{\pref}[1]{``\nameref{#1}''}
\newcommand{\clp}[1]{\lceil #1\rceil_{+}}
\newcommand{\flp}[1]{\lfloor #1\rfloor_{+}}
\newcommand{\nlog}[1]{\operatorname{lg}#1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ev}[2]{\langle #1\rangle_{#2}}
\newcommand{\Cfg}[1]{\mathcal P(\nset{#1})}
\newcommand{\Bits}[1]{\{0,1\}^{\nset{#1}}}
\newcommand{\bit}[2]{\mathbf 1_{#1}(#2)}
\newcommand{\Mloc}[3]{#1_{#2#3}}
\newcommand{\hamS}[3]{\mathcal H^{#2}_{#1}(#3)}
\newcommand{\hamB}[2]{\mathcal H_{#1}(#2)}
\newcommand{\scard}[2]{\sigma_{#1}(#2)}
\newcommand{\scount}[1]{\sigma(#1)}
\newcommand{\gs}[2]{\mathcal G_{#1}(#2)}
\newcommand{\smin}[3]{s^{*}_{#1,#2}(#3)}
\newcommand{\Sp}[3]{S_{#1}(#2,#3)}
\newcommand{\Nr}[2]{N_{#1}(#2)}
\newcommand{\lmin}[1]{\lambda_{\min}(#1)}
\newcommand{\lmax}[1]{\lambda_{\max}(#1)}
\newcommand{\cond}[1]{\kappa(#1)}
\newcommand{\thr}[1]{\tau(#1)}
\newcommand{\Ext}[3]{E(#1;#2,#3)}
\newcommand{\ffr}[1]{f_{#1}}
\newcommand{\cfr}[1]{c_{#1}}
\newcommand{\vmv}[1]{#1#1^{*}}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\RP}{\mathrm{RP}}
\newcommand{\EntR}{\mathrm{Ent}}
\newcommand{\BT}[2]{T_0(#1,#2)}
\newcommand{\TT}[2]{T(#1,#2)}
\newcommand{\Sep}[3]{\operatorname{Sep}(#1,#2,#3)}
\newcommand{\Lap}[1]{L_{#1}}
\newcommand{\xv}[3]{y^{#1}_{#2#3}}
\newcommand{\Dloc}[3]{D^{#1}_{#2#3}}
\newcommand{\Dop}[2]{\mathcal D_{#1}(#2)}
\newcommand{\den}[4]{d^{#1}_{#3#4}(#2)}
\newcommand{\Qen}[3]{Q_{#1}(#2;#3)}
\newcommand{\Vs}[1]{V(#1)}
\newcommand{\side}[3]{s^{#1}_{#2,#3}}
\newcommand{\tw}[1]{W(#1)}
\newcommand{\sglw}[3]{#3\,\mathbf e_{#1#2}}
\newcommand{\Simul}[6]{\operatorname{Sim}_{#1,#2,#3}(#4;#5,#6)}
\newcommand{\Gc}[1]{G_{#1}}
\newcommand{\Ac}[1]{A_{#1}}
\newcommand{\Bc}[1]{B_{#1}}
\newcommand{\Tc}[2]{T_{#1,#2}}
\newcommand{\Dc}[2]{D_{#1,#2}}
\newcommand{\Cc}[2]{C_{#1,#2}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\re}{Re}

\title{Sparsification and non-redundancy of two-qubit Hamiltonians with a fixed interaction}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Sparsification of two-qubit Hamiltonians with a fixed interaction}

\hypersetup{
  pdftitle={Sparsification and non-redundancy of two-qubit Hamiltonians with a fixed interaction},
  pdfauthor={Yifeng Li},
  pdfsubject={We classify the worst-case support size of spectral sparsifiers for sums of copies of a fixed nonzero positive semidefinite two-qubit interaction M on ordered pairs of distinct qubits: for n qubits and 0 < eps < 1, S is the largest, over nonnegative edge weights, of the least number of edges of a nonnegative reweighting supported on the weighted edges that preserves the energy of every state within factors 1 +- eps. For every fixed 0 < eps < 1, S equals 1 or n, or is of order n or n\textasciicircum 2, or lies between floor(n/2) and O\_M(n ln\textasciicircum 8(2n)/eps\textasciicircum 2), according to the type of M and the error. For singular interactions whose range contains an entangled vector we prove upper bounds of O\_M(n ln\textasciicircum 7(2n)/eps\textasciicircum 2) for unit weights and O\_M(n ln\textasciicircum 8(2n)/eps\textasciicircum 2) for arbitrary nonnegative weights. With N the largest size of an edge set in which every deletion changes the common kernel, we characterise exactly when, at fixed error, S is bounded by N times a power of ln(2n). The exceptions occur below the threshold (kappa\textasciicircum 2 - 1)/(kappa\textasciicircum 2 + 1), with kappa the condition number, of a positive definite interaction or of the positive definite factor of a product whose other factor has rank one, and there some d > 0 satisfies S >= d n N for all n >= 2. The main technical ingredient is a comparison theorem for biased exchange operators in bounded site fields. All results are formalised in Lean 4},
  pdfkeywords={Hamiltonian sparsification, non-redundancy, two-local Hamiltonians, Loewner order, biased exchange operators, comparison of Dirichlet forms, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We classify the worst-case support size of spectral sparsifiers for sums of copies of a fixed
nonzero positive semidefinite two-qubit interaction $M$ on ordered pairs of distinct qubits: for
$n$ qubits and $0<\varepsilon<1$, $S$ is the largest, over nonnegative edge weights, of the least
number of edges of a nonnegative reweighting supported on the weighted edges that preserves the
energy of every state within factors $1\pm\varepsilon$. For every fixed $0<\varepsilon<1$, $S$
equals $1$ or $n$, or is of order $n$ or $n^2$, or lies between $\fl{n/2}$ and
$O_M(n\ln^8(2n)/\varepsilon^2)$, according to the type of $M$ and the error. For singular
interactions whose range contains an entangled vector we prove upper bounds of
$O_M(n\ln^7(2n)/\varepsilon^2)$ for unit weights and $O_M(n\ln^8(2n)/\varepsilon^2)$ for arbitrary
nonnegative weights. With $N$ the largest size of an edge set in which every deletion changes the
common kernel, we characterise exactly when, at fixed error, $S$ is bounded by $N$ times a power of
$\ln(2n)$. The exceptions occur below the threshold $(\kappa^2-1)/(\kappa^2+1)$, with $\kappa$ the
condition number, of a positive definite interaction or of the positive definite factor of a product
whose other factor has rank one, and there some $d>0$ satisfies $S\ge dnN$ for all $n\ge2$. The main
technical ingredient is a comparison theorem for biased exchange operators in bounded site fields.
All results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


Fix a positive semidefinite two-qubit matrix $M$. A nonnegative weight matrix $w$ on $n$ qubits gives
the Hamiltonian $\hamB Mw=\sum_{i\ne j}w_{ij}\Mloc Mij$ over ordered pairs of distinct sites. Let
$S=\Sp Mn\varepsilon$ be the largest, over nonnegative $w$, of the least number of pairs of a
nonnegative reweighting of the weighted pairs that keeps the energy of every state within the factors
$1\pm\varepsilon$, and $N=\Nr Mn$ the largest size of a set of pairs each of whose deletions changes the
common kernel (\cref{def:local}); $N\le S$ for $0\le\varepsilon<1$ (\cref{thm:weighted}(a)). Basu, Brakensiek and
Putterman ask, for one positive semidefinite predicate matrix of arbitrary arity acting on ordered
tuples of distinct qubits, how $\mathrm{SPR}(M,n,\varepsilon)$ compares with $\mathrm{NRD}(M,n)$, and when
the former is $\widetilde O_M$ of the latter \cite[pp.~12--15 and Question~10.1, p.~63]{BBP}, where
constants in $O_M$ depend only on the arity and on $M$ \cite[p.~13]{BBP}; their $\mathrm{NRD}(M,n)$ is
$\Nr Mn$. We determine, for each fixed error $0<\varepsilon<1$, which two-qubit matrices satisfy this
comparison for unit inputs, and we establish the corresponding classification for arbitrary
nonnegative input weights, with explicit dependence on the error.

The classical predicate with values $(0,0,1,2)$ shows that the error matters. It shows that ordinary
non-redundancy does not determine valued sparsification, with quadratic size at sufficiently small
constant error \cite[Remark~6.2, pp.~35--36; Theorem~6.4 and Lemma~6.6, p.~36]{BGP}. At sufficiently
small constant error, Khanna, Putterman and Sudan characterise valued sparsification up to
polylogarithmic factors by disjoint non-redundancy \cite[Corollary~1.6, p.~12]{KPS}, and their
Claim~7.2 and Corollary~7.3 give $\Omega(n^2)$ terms for this predicate at some constant error
\cite[pp.~81--82]{KPS}. As a two-qubit matrix it is $\diag(0,1)\otimes\diag(1,2)$: the matrix
$\diag(0,1)$ is positive semidefinite of rank one, and $\diag(0,1)\otimes\diag(1,2)$ is the diagonal
matrix with entries $0,0,1,2$ at $(0,0),(0,1),(1,0),(1,1)$.
\Cref{cor:valued} gives its sizes on both sides of $\varepsilon=3/5$.

\needspace{10\baselineskip}
\begin{corollary}\label{cor:valued}
Let $P\succeq0$ be a $2\times2$ matrix of rank one, $M\in\{P\otimes\diag(1,2),\diag(1,2)\otimes P\}$
and $n\ge2$. Then $\Nr Mn=n$; for $0\le\varepsilon<3/5$,
\[
\fl{n/2}\Bigl\lceil\frac{3-5\varepsilon}{3-\varepsilon}\bigl(n\monus\fl{n/2}\bigr)\Bigr\rceil_+\le\Sp Mn\varepsilon;
\]
and $\Sp Mn\varepsilon=n$ for $3/5\le\varepsilon<1$.
\end{corollary}

\begin{proof}
$B=\diag(1,2)\succ0$ has $\lmin B=1$ and $\lmax B=2$, so $\ffr B=3-5\varepsilon$ and
$\cfr B=(3-5\varepsilon)/(3-\varepsilon)$. \Cref{thm:classification}(c)(3) gives $\Nr Mn=n$, and
$\Sp Mn\varepsilon=n$ when $\ffr B\le0$, that is $\varepsilon\ge3/5$. The order of the factors does not
change $\Sp Mn\varepsilon$, and for $\varepsilon<3/5$ the lower bound is
\cref{prop:matching}(c) for $P\otimes B$, with unit vectors $p,q$ for the eigenvalues $\mu>0$ and $0$
of $P$, $u=(1,0)$, $v=(0,1)$, $\alpha=1$ and $\beta=2$.
\end{proof}

\paragraph{Sizes and non-redundancy.} By \cref{thm:classification}(a)(1) a nonzero $M\succeq0$ is
positive definite, a product $\vmv p\otimes B$ or $B\otimes\vmv p$, or singular with a vector of
invertible reshape in its range. In the last case clause (e) gives $C\in\R$ such that for all
$n\ge2$ and $0<\varepsilon<1$ unit inputs admit sparsifiers with at most $Cn\ell^7/\varepsilon^2$ terms
and nonnegative inputs with at most $Cn\ell^8/\varepsilon^2$, $\ell=\ln(2n)$, while some unit input
needs $\fl{n/2}$. For unit inputs at fixed
$0<\varepsilon<1$, \cref{thm:weighted}(f),(g) answer the two-qubit case of \cite[Question~10.1]{BBP}:
if the threshold predicate $\BT M\varepsilon$ of \cref{def:local} fails, there is $C\in\R$ such that
every loopless unit instance on $n\ge2$ sites has an $\varepsilon$-sparsifier of size at most
$C\ell^7\card{H'}$ for some loopless non-redundant $H'$; if it holds, some unit instance on each
$n\ge2$ sites forces size at least $cn\card{H'}$ for every loopless non-redundant $H'$, with one $c>0$.
For arbitrary weights, \cref{thm:weighted}(b),(c) give the same dichotomy with the predicate
$\TT M\varepsilon$ defined before \cref{thm:weighted}: some $C\in\R$ has $S\le C\ell^8N$ for all $n\ge2$ if and only if $\TT M\varepsilon$
fails, and otherwise $dnN\le S$ for all $n\ge2$ with an explicit $d>0$. On the good side one constant
serves every error at the cost $\varepsilon^{-2}$ (\cref{thm:weighted}(d)), and on the bad side no
power of $\ell$ suffices (\cref{thm:weighted}(e)). After the question the authors suggest projections
as a first case \cite[p.~63]{BBP}; for $M^2=M$ and $\varepsilon>0$ neither predicate holds
(\cref{cor:projections}). Basu, Brakensiek, Kothari and Putterman propose as a goal the classification
of the sparsifiability of all $2$-local Hamiltonian systems \cite[Section~9]{BBKP}; the theorems of this
paper treat a fixed two-qubit interaction.

\paragraph{Biased exchange.} For a field $s$ the vectors $s_i\ket{10}-s_j\ket{01}$ give local terms
$\Dloc sij$ and $\Dop su=\sum_{i<j}u_{ij}\Dloc sij$ (\cref{def:exchange}). \Cref{thm:biased} states
$\Dop su\preceq146(128/49)^m\Dop sw$ for all graph weights with $\Lap u\preceq\Lap w$ and all fields with
$1\le s_i\le(\sqrt{8/7})^m$; \cref{sec:bias} derives from it a form for the exclusion process
(\cref{cor:field}), a rescaling to fields of bounded ratio and two-sided forms. \Cref{lem:energy} gives
a factor $146\cdot2^{\clp{16K^2\ln K}}K^4$ for the energies $\den s\psi ij$ with $s_i\in[a,aK]$, and an
endpoint bound along arbitrary walks.

\paragraph{One reweighting on a cut.} \Cref{thm:cuts}(a) bounds $\smin M\varepsilon w$ for
every $M\succeq0$ that is not $P\otimes B$ or $B\otimes P$ with $\rank P=1$, with constants chosen before
$n$, $\varepsilon$ and $w$: by $Cn\ell^7/\varepsilon^2$ on a cut, and, when the nonzero weights lie
in $[\theta,R\theta]$, in terms of $q=\nlog\flp R+1$ and, on a cut, of the number of active sites. Part
(b) gives the cut bounds with explicit constants for one reweighting serving $m$ side fields at once,
and this is what the interaction needs. For $n\le1$ both sides of \cref{thm:biased} vanish, as
$\Dop su=0$ for all $s$ and $u$, and for $m=0$ the zero reweighting gives
$\Simul L\alpha\beta w\varepsilon t$ of \cref{def:exchange} for all $n$, $L$, $w$, $\varepsilon\in\R$ and $t\ge0$.
On a cut, local unitaries on the two sides bring each summand
of $M$ whose vector has invertible reshape to a biased exchange form with its own side field
(\cref{lem:frames}). A vector of the spectral factorisation of $M$ may have singular reshape;
reserving an entangled direction of the range repairs this (\cref{prop:entangled}). It suffices to
find a single output preserving every summand for every state; this stronger requirement enables the
reduction to simultaneous sparsification of side fields. The proof of the upper bounds follows the
route of Basu, Brakensiek, Kothari and Putterman: the spectral decomposition of the complete graph
\cite[Proposition~3.4, Lemmas~3.5 and~4.3]{BBKP}, sampling on expanders, expander decomposition and
the movement of light edges between heavy components \cite[Lemma~6.1, Theorem~7.1, Section~8]{BBKP};
the theorems of this paper extend it to biased exchange terms and to finitely many side fields.

\paragraph{Earlier work.} For one binary predicate at fixed error, sparsifiers need $\Omega(n^2)$
constraints on some instances or have $O(n/\varepsilon^2)$ constraints on every weighted instance,
decided for Boolean predicates by the number of accepting inputs \cite[Theorem~3.7, p.~7]{FK} and on
finite domains by a singleton restriction to a $2\times2$ product \cite[Theorem~2, p.~3]{BZ}.
Brakensiek and Guruswami bound the sparsifier size of ordinary instances of a relation $R$ between the
non-redundancy of the complementary relation $\bar R$ and $O(\mathrm{NRD}(\bar R,n)(r\log n)^6/\varepsilon^2)$,
and that of weighted instances between $\mathrm{CL}(\bar R,n)-1$ and
$O(\mathrm{CL}(\bar R,n)(r\log n)^6/\varepsilon^2)$, $\mathrm{CL}$ being the chain length
\cite[Theorems~1.2 and~5.5, pp.~3, 34]{BG}. For Hamiltonians, Basu, Brakensiek and Putterman give the
product criterion and the lower bounds for singular factors \cite[Lemma~2.8, p.~16; Claim~7.1 and
Theorem~7.2, pp.~52--53; Claim~8.6, p.~56]{BBP}, $O_M(n/\varepsilon^2)$ terms for a full-rank predicate on
unit terms \cite[Theorem~5.2, p.~37]{BBP}, and $\widetilde O_r(n/\varepsilon^2)$ terms for shifted
Pauli strings \cite[Theorem~1.1, p.~2]{BBP}.
They state $\mathrm{NRD}(M,n)=\Theta(n)$ for every nonzero two-qubit predicate matrix other than a
product of two rank-one factors \cite[Theorems~1.6 and~8.1, pp.~6, 53]{BBP}, with the upper bound
$O(n)$ for a range containing a vector of invertible reshape \cite[Lemma~8.5, p.~56]{BBP}.
\Cref{thm:classification}(b)(4) gives $\Nr Mn=1$ for $M\succ0$ and $n\ge2$, so that the bound of order
$n$ printed there does not hold in that case; item (2) of their proof \cite[p.~54]{BBP} invokes their
Lemma~2.8, whose hypothesis \cite[p.~16]{BBP} is that $M$ is not of full rank. Weighted Quantum Cut has
sparsifiers with $O(n\log^{11}n/\varepsilon^2)$ terms \cite[Theorem~8.10, p.~30]{BBKP}. For homogeneous
swaps, Koide obtains at most $\cl{360\cdot89^2d\rank(L_G)/\varepsilon^2}$ terms in local dimension $d$
for a graph $G$ with Laplacian $L_G$, and states an interchange comparison with factor $(2+\sqrt{54})^2$
\cite[Theorems~1.1 and~1.2, pp.~2--3]{Koide}. Li obtains at most $126187200^2P^2n/\varepsilon^2$ terms
with one reweighting for all local dimensions $2\le p\le P$ and proves the comparison with factor $146$
for every unitary representation \cite[Theorems~1.3 and~1.1, pp.~4, 3]{LiIP}, verified in batch
\texttt{B0118}, which batch \texttt{B0173} imports with \texttt{B0167} \cite{B0118,B0167}; the proofs
below use this factor $146$. For $s\equiv1$ Chen bounds the exchange of one pair by the effective
resistance \cite[Theorem~1, p.~1]{Chen}; path comparisons in a field are recalled before
\cref{lem:energy}.

\paragraph{What is new.} \Cref{thm:biased} extends the qubit case of \cite[Theorem~1.1]{LiIP} to
bounded site fields, and \cref{thm:classification}(e) uses it to treat the singular interactions with
entangled range. \Cref{thm:weighted} gives a matrix criterion with an exact error threshold, in unit
and in weighted form. Batch \texttt{B0156} already gives a common reweighting with at most
$Cn\ell^7/\varepsilon^2$ terms for any fixed finite family of side fields on a cut
(\path{bipartiteWeightedSparsification} in \path{B0156/Reduction/WeightedSparsification.lean}) and
bounds linear in the logarithm of the weight ratio and in the number of active sites
(\path{boundedRatioSparsification} in \path{B0156/Reduction/BoundedRatio.lean}), with constants not
given explicitly; \cref{thm:cuts}(b) supplies explicit constants, including the dependence on the
number of fields, by relative signing. An open problem is stated in \cref{sec:open}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0156}{\texttt{B0156}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0173}{\texttt{B0173}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where clauses (a)(1), (b)(2), (b)(3), (c)(2), (c)(4)
and (e) of \cref{thm:classification}, \cref{thm:weighted}(f),(g) and \cref{thm:biased} are the results
\texttt{R0380}, \texttt{R0381} and \texttt{R0382}, and clauses (a)(2), (b)(4), (c)(1), (c)(3) and (d)
of \cref{thm:classification}, \cref{lem:isolating} with \cref{thm:weighted}(a)--(c), \cref{lem:energy}
and clauses (a)(1), (a)(2) and (b) of \cref{thm:cuts} are the results \texttt{R0435}, \texttt{R0436},
\texttt{R0437} and \texttt{R0438}; and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0057/lean}{\texttt{papers/P0057/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0057/lean-exact}{\texttt{papers/P0057/lean-exact}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Model and main theorems}\label{sec:defs}


The natural numbers $\N$ contain $0$, and $\nset n=\{0,\dots,n-1\}$. All scalar inequalities and
coefficients are real unless a natural operation is written: $\fl{a/b}$ is natural division and
$a\monus b=\max(a-b,0)$ natural subtraction. We put $x/0=0$, $\ln0=0$ and $\nlog0=0$. For $x\in\R$,
$\cl x$ is the integer ceiling, $\clp x$ and $\flp x$ are the natural ceiling and floor (both $0$ for
$x\le0$), and for $x\in\N$ with $x\ge1$, $\nlog x$ is the largest $k$ with $2^k\le x$. We write $\ln$
for the natural logarithm, and for given $n$ put $\ell=\ln(2n)$, $h=\fl{n/2}$ and $k=n\monus h$. In
$\N$ the infimum of the empty set is $0$, and the supremum of a set that is empty or not bounded
above is $0$. Matrices act on column vectors, $X^*$ is the conjugate transpose, real scalars act on
complex matrices through $\R\subseteq\C$, and $\ev X\psi=\psi^*X\psi$. A complex (real) square
matrix $X$ is positive semidefinite, $X\succeq0$, if it is Hermitian (symmetric) with
$\psi^*X\psi\ge0$ for all $\psi$, and positive definite, $X\succ0$, if moreover $\psi^*X\psi>0$ for
$\psi\ne0$; $X\preceq Y$ means $Y-X\succeq0$. Two-qubit matrices are complex matrices indexed by
$\{0,1\}^2$, and $(P\otimes B)_{(a,b),(a',b')}=P_{aa'}B_{bb'}$.

\begin{definition}\label{def:spectral}
Let $\iota$ be a finite set and $X$ a complex $\iota\times\iota$ matrix.
\begin{enumerate}[label=(\alph*)]
\item For $a,b\in\R$, $\Ext Xab$ means $aI\preceq X\preceq bI$, $Xv=av$ for some $v\ne0$ and
$Xv=bv$ for some $v\ne0$.
\item $\lmin X$ and $\lmax X$ are the infimum and the supremum in $\R$ of the set of $r\in\R$ for
which $X-rI$ is singular ($0$ if this set is empty), $\cond X=\lmax X/\lmin X$, and $\thr\kappa=(\kappa^2-1)/(\kappa^2+1)$ for
$\kappa\in\R$.
\item For $\varepsilon\in\R$ put $\ffr X=(1-\varepsilon)\lmax X^2-(1+\varepsilon)\lmin X^2$ and
$\cfr X=\ffr X/(\ffr X+2\varepsilon\lmin X\lmax X)$; the dependence on $\varepsilon$ is not shown.
\end{enumerate}
\end{definition}

Configurations are bit strings $x\in\Bits n$, and a subset $U\subseteq\nset n$ is identified with its
indicator string $\bit U{\cdot}$, where $\bit Ui=1$ if $i\in U$ and $\bit Ui=0$ otherwise. The
definition below gives side by side the subset form of batch \texttt{B0156} and the bit-string form
of batch \texttt{B0173}; each statement says in which form it is made.

\begin{definition}\label{def:local}
Let $M$ be a two-qubit matrix, $n\in\N$ and $\varepsilon\in\R$.
\begin{enumerate}[label=(\alph*)]
\item For $i,j\in\nset n$, not necessarily distinct, the \emph{local term} $\Mloc Mij$ in the
\emph{bit-string form} is the matrix indexed by $\Bits n$ with entry $M_{(x_i,x_j),(y_i,y_j)}$ at
$(x,y)$ if $x_k=y_k$ for all $k\notin\{i,j\}$, and $0$ otherwise; in the \emph{subset form} it is the
matrix indexed by $\Cfg n$ with entry $M_{(\bit Ui,\bit Uj),(\bit Vi,\bit Vj)}$ at $(U,V)$ if
$U\setminus\{i,j\}=V\setminus\{i,j\}$, and $0$ otherwise.
\item Subset form. For $H\subseteq\nset n\times\nset n$ and $w_0,v\colon\nset n\times\nset n\to\R$
let $\hamS MH{w_0}=\sum_{(i,j)\in H}w_0(i,j)\Mloc Mij$. The set $H$ is \emph{loopless} if $i\ne j$
for all $(i,j)\in H$. The function $v$ is an \emph{$\varepsilon$-sparsifier} of $(H,w_0)$ if $v\ge0$
on all pairs, $v=0$ outside $H$ and
$(1-\varepsilon)\hamS MH{w_0}\preceq\hamS MHv\preceq(1+\varepsilon)\hamS MH{w_0}$; its \emph{size}
is $\scard Hv=\card{\{e\in H:v(e)\ne0\}}$. \emph{Unit weights} are the constant function $1$.
The ground space $\gs MH$ is the intersection of the kernels of $\Mloc Mij$, $(i,j)\in H$, in $\C^{\Cfg n}$, and $H$
is \emph{non-redundant} if for every $e\in H$ there is $\psi\colon\Cfg n\to\C$ with
$\Mloc M{i'}{j'}\psi=0$ for all $(i',j')\in H\setminus\{e\}$ and $\Mloc M{e_1}{e_2}\psi\ne0$.
\item Bit-string form. For $w,w'\in\R^{\nset n\times\nset n}$ let
$\hamB Mw=\sum_{i\ne j}w_{ij}\Mloc Mij$, $\scount w=\card{\{(i,j):i\ne j,\ w_{ij}\ne0\}}$ and
$\tw w=\sum_{i\ne j}w_{ij}$, and let $\sglw ijt$ be the matrix with entry $t$ at $(i,j)$ and $0$
elsewhere. Then $w'$ is an \emph{$\varepsilon$-sparsifier} of $w$ if $w'_{ij}\ge0$ for all $i,j$,
$w'_{ij}=0$ whenever $i\ne j$ and $w_{ij}=0$, and
$(1-\varepsilon)\hamB Mw\preceq\hamB M{w'}\preceq(1+\varepsilon)\hamB Mw$. The number
$\smin M\varepsilon w$ is the infimum in $\N$ of the sizes $\scount{w'}$ of the $\varepsilon$-sparsifiers $w'$ of $w$, and
$\Sp Mn\varepsilon$ is the supremum in $\N$ of $\smin M\varepsilon w$ over all $w$ with $w_{ij}\ge0$
for all $i,j$. For finite $E\subseteq\nset n\times\nset n$, the ground space $\gs ME$ is the intersection of the
kernels of $\Mloc Mij$, $(i,j)\in E$, in $\C^{\Bits n}$ (the whole space for $E=\emptyset$); $E$ is
\emph{non-redundant} if $i\ne j$ for all $(i,j)\in E$ and $\gs M{E\setminus\{e\}}\ne\gs ME$ for
every $e\in E$, and $\Nr Mn$ is the supremum in $\N$ of the cardinalities of non-redundant sets. We
write $S$ and $N$ for $\Sp Mn\varepsilon$ and $\Nr Mn$ when $M,n,\varepsilon$ are fixed.
\item $\LP(M)$ holds if $M=\vmv p\otimes B$, and $\RP(M)$ if $M=B\otimes\vmv p$, for some
$p\in\C^2\setminus\{0\}$ and some $B\succeq0$ of order two with $B\ne0$; $\EntR(M)$ holds if
$\det\bigl[(Mz)_{(a,b)}\bigr]_{a,b\in\{0,1\}}\ne0$ for some $z\in\C^{\{0,1\}^2}$. $\BT M\varepsilon$
holds if either $M\succ0$ and $\Ext Mab$ with $(1+\varepsilon)a^2<(1-\varepsilon)b^2$ for some
$a,b\in\R$, or there are $p\in\C^2\setminus\{0\}$, $B\succ0$ of order two and $a,b\in\R$ with
$\Ext Bab$, $(1+\varepsilon)a^2<(1-\varepsilon)b^2$ and $M\in\{\vmv p\otimes B,B\otimes\vmv p\}$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:exchange}
Let $s\colon\nset n\to\R$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Graph weights} are $u\colon\nset n\times\nset n\to\R$ with $u_{ij}=u_{ji}\ge0$ and
$u_{ii}=0$ for all $i,j$. The Laplacian of $u$ is the real matrix $\Lap u$ with
$(\Lap u)_{ii}=\sum_ku_{ik}$ and $(\Lap u)_{ij}=-u_{ij}$ for $i\ne j$ in batch \texttt{B0156}, and
$\Lap u=\diag(\sum_ju_{ij})_i-u$ in batch \texttt{B0173}.
\item In the subset form, $\xv sij\in\C^{\{0,1\}^2}$ has entries $s_i$ at $(1,0)$, $-s_j$ at
$(0,1)$ and $0$ elsewhere, $\Dloc sij=\Mloc{({\xv sij}{\xv sij}^*)}ij$, and
$\Dop su=\sum_{i<j}u_{ij}\Dloc sij$ for $u\colon\nset n\times\nset n\to\R$.
\item For $\psi\colon\Bits n\to\C$ and $i,j\in\nset n$ let $x^{(ij)}$ be $x$ with the values at $i$
and $j$ exchanged, and
\[
\den s\psi ij=\sum_{x\in\Bits n,\ x_i=1,\ x_j=0}\abs{s_i\psi(x)-s_j\psi(x^{(ij)})}^2,
\]
so that $\den s\psi ii=0$. For $w\in\R^{\nset n\times\nset n}$ put
$\Qen sw\psi=\sum_{i,j}w_{ij}\den s\psi ij$ and
$\Vs w=\{i:w_{ij}\ne0\text{ or }w_{ji}\ne0\text{ for some }j\}$; $w$ is \emph{carried by a cut}
if there is $L\subseteq\nset n$ with $i\in L$ and $j\notin L$ whenever $w_{ij}\ne0$.
\item For $L\subseteq\nset n$ and $\alpha,\beta\in\R$, $\side L\alpha\beta(x)=\alpha$ for $x\in L$
and $\beta$ otherwise. For $\alpha,\beta\colon\nset m\to\R$ and $\varepsilon,t\in\R$,
$\Simul L\alpha\beta w\varepsilon t$ holds if there is $v\in\R^{\nset n\times\nset n}$ with
$v_{ij}\ge0$ for all $i,j$, $v_{ij}=0$ whenever $w_{ij}=0$, $\scount v\le t$, and, for all
$\nu\in\nset m$ and all $\psi$, with $r=\side L{\alpha_\nu}{\beta_\nu}$,
$(1-\varepsilon)\Qen rw\psi\le\Qen rv\psi\le(1+\varepsilon)\Qen rw\psi$.
\end{enumerate}
\end{definition}

\begin{remark}\label{rem:supports}
In the subset form let $M$ be a two-qubit matrix.
\begin{enumerate}[label=(\alph*)]
\item Let $\varepsilon\in\R$, $H\subseteq\nset n\times\nset n$ finite, $w_0\colon\nset n\times\nset
n\to\R$ and $H^+=\{e\in H:w_0(e)\ne0\}$. Every $\varepsilon$-sparsifier $v$ of $(H^+,w_0)$ is an
$\varepsilon$-sparsifier of $(H,w_0)$ with $v(e)=0$ whenever $w_0(e)=0$, and
$\scard Hv=\scard{H^+}v$. Hence, if $P$ is a property of natural numbers such that every loopless
$H'\subseteq\nset n\times\nset n$ and every $w'\ge0$ admit an $\varepsilon$-sparsifier $v'$ of
$(H',w')$ with $P(\scard{H'}{v'})$, then for loopless $H$ and $w_0\ge0$ the pair $(H,w_0)$ has an
$\varepsilon$-sparsifier $v$ with $v(e)=0$ whenever $w_0(e)=0$ and $P(\scard Hv)$.
\item A finite $H\subseteq\nset n\times\nset n$ is non-redundant if and only if
$\gs M{H\setminus\{e\}}\ne\gs MH$ for every $e\in H$.
\item If $M\succeq0$, $\det M=0$ and $\EntR(M)$, there is $C\in\R$ such that the sparsifier for the
weighted bound $Cn\ell^8/\varepsilon^2$ of \cref{thm:classification}(e) can be chosen with $v(e)=0$
whenever $w_0(e)=0$.
\end{enumerate}
\end{remark}

\begin{proof}
(a) Since $v$ vanishes outside $H^+$, it vanishes outside $H$, on $H\setminus H^+$ and wherever
$w_0(e)=0$. Both Hamiltonians and the support count are unchanged
upon replacing $H^+$ by $H$, because the pairs of $H\setminus H^+$ carry $w_0=0$ and $v=0$. For the
second statement apply the hypothesis to the loopless set $H^+$ and then the first. (b) Always
$\gs MH\subseteq\gs M{H\setminus\{e\}}$, and a vector of the larger space lies outside $\gs MH$
exactly when $\Mloc M{e_1}{e_2}$ does not annihilate it; such vectors are the witnesses for $e$.
(c) Apply (a) to \cref{thm:classification}(e).
\end{proof}


The clauses of \cref{thm:classification} marked ``in subset form'', \cref{thm:biased} and
\cref{thm:weighted}(f),(g) use the subset form of \cref{def:local}; the other statements use the
bit-string form. The first theorem lists the orders of growth of $S$.

\needspace{12\baselineskip}
\begin{theorem}\label{thm:orders}
Let $0<\varepsilon<1$, let $P,B$ be $2\times2$ matrices with $P\succeq0$ of rank one, and write
$S=\Sp Mn\varepsilon$. For the two-qubit matrices $M$ of the rows below the bounds hold for every
$n\ge2$; the constants $c,C>0$ depend on $M$ and $\varepsilon$ and are chosen before $n$, except in
row \textup{(d)}, where one $C>0$ serves all $0<\varepsilon<1$ and $n\ge2$.
\begin{center}
\begin{tabular}{lll}
 & interaction and condition & bounds\\
\textup{(a)} & $M\succ0$, $\thr{\cond M}\le\varepsilon$ & $S=1$\\
 & $M\succ0$, $\varepsilon<\thr{\cond M}$ & $cn\le S\le Cn$\\
\textup{(b)} & $M\in\{P\otimes B,B\otimes P\}$, $B\succ0$, $\thr{\cond B}\le\varepsilon$ & $S=n$\\
 & $M\in\{P\otimes B,B\otimes P\}$, $B\succ0$, $\varepsilon<\thr{\cond B}$ & $cn^2\le S\le Cn^2$\\
\textup{(c)} & $M\in\{P\otimes B,B\otimes P\}$, $B\succeq0$, $B\ne0$, $B\not\succ0$ & $cn^2\le S\le Cn^2$\\
\textup{(d)} & $M\succeq0$, $M\ne0$, $M\not\succ0$, $M$ not as in (b), (c) & $\fl{n/2}\le\Nr Mn\le S\le Cn\ell^8/\varepsilon^2$
\end{tabular}
\end{center}
In row \textup{(d)}, ``not as in (b), (c)'' means that $M\ne P\otimes B$ and $M\ne B\otimes P$
for all such $P$ and all $B\succeq0$ of order two.
\end{theorem}

\begin{proof}
For $X\succ0$ we have $\lmin X>0$ and $\thr{\cond X}=(\lmax X^2-\lmin X^2)/(\lmax X^2+\lmin X^2)$,
so $\thr{\cond X}\le\varepsilon$ if and only if $\ffr X\le0$. (a) Use \cref{thm:classification}(b)(4)
and $n\le3\fl{n/2}$ with $c=\cfr M/3$, and $C=7200\cond M/\varepsilon^2+1$ from the full-rank
estimate $\Sp Mn\varepsilon\le\clp{7200\cond M\,n/\varepsilon^2}$ for $n\ge1$ of batch
\texttt{B0173} (\texttt{sparsificationNumber\_le\_posDef}). (b), (c) The order of the factors does
not change $\Sp Mn\varepsilon$; the first case is \cref{thm:classification}(c)(3). Otherwise
$\ffr B>0$ ($\lmin B=0<\lmax B$ if $B$ is singular), \cref{prop:matching}(c) gives
$\clp{\cfr B\fl{n^2/4}}\le\Sp Mn\varepsilon$, always $\Sp Mn\varepsilon\le n(n-1)$
(\pref{prf:witnesses}), and $n^2\le8\fl{n^2/4}$ gives $c=\cfr B/8$, $C=1$. (d) Combine
\cref{thm:classification}(a)(2), \cref{thm:weighted}(a) and the bound
$\Sp Mn\varepsilon\le4\Cc Kmn\ell^8/\varepsilon^2$ proved in \pref{prf:return}.
\end{proof}

The rows of \cref{thm:orders} come from the following statements, grouped by the type of the
interaction.

\begin{theorem}\label{thm:classification}
Let $M$ be a two-qubit matrix, and let $P,Q,B$ denote $2\times2$ matrices. In the clauses in
subset form all sets $H$ are loopless subsets of $\nset n\times\nset n$, all inputs satisfy
$w_0\ge0$, and for $a,b,\varepsilon\in\R$ we put $g=(1-\varepsilon)b^2-(1+\varepsilon)a^2$ and
$x_0=g/(g+2\varepsilon ab)$. In the clauses in bit-string form $n\in\N$ and $0\le\varepsilon<1$
are arbitrary, with $n\ge2$ where this is stated.
\begin{enumerate}[label=(\alph*)]
\item General interactions.
\begin{enumerate}[label=(\arabic*)]
\item If $M\succeq0$ and $M\ne0$, then $M\succ0$, $\LP(M)$, $\RP(M)$, or ($\det M=0$ and $\EntR(M)$);
if moreover $\EntR(M)$, then neither $\LP(M)$ nor $\RP(M)$ holds.
\item In bit-string form, if $M\succeq0$, $M\ne0$ and $M$ is not positive definite, then
$\fl{n/2}\le\Nr Mn$.
\end{enumerate}
\item Positive definite interactions. Let $M\succ0$.
\begin{enumerate}[label=(\arabic*)]
\item In subset form, if $\Ext Mab$ and $0<\varepsilon<1$, then for every $n\in\N$ every
$(H,w_0)$ has an $\varepsilon$-sparsifier $v$ with $\scard Hv\le\flp{4\ln2\,(b/a)(n+1)/\varepsilon^2}+1$.
\item In subset form, if $\Ext Mab$, $0<\varepsilon<1$ and $(1-\varepsilon)b^2\le(1+\varepsilon)a^2$,
then for every $n$ every $(H,w_0)$ has an $\varepsilon$-sparsifier $v$ with $\scard Hv\le1$.
\item In subset form, if $\Ext Mab$, $0<\varepsilon<1$ and $(1+\varepsilon)a^2<(1-\varepsilon)b^2$,
then for every $n\ge2$ some $H$ has $x_0\fl{n/2}\le\scard Hv$ for every $\varepsilon$-sparsifier $v$
of $(H,1)$.
\item In bit-string form, for $n\ge2$: $\Nr Mn=1$. If in addition $\ffr M\le0$, then
$\Sp Mn\varepsilon=1$, and for every $w$ with all entries $w_{ij}\ge0$ and all $i\ne j$ with
$w_{ij}>0$, the matrix $\sglw ijt$ with $t=(1-\varepsilon)\lmax M\,\tw w/\lmin M$ is an
$\varepsilon$-sparsifier of $w$. If instead $\ffr M>0$, then $\clp{\cfr M\fl{n/2}}\le\Sp Mn\varepsilon$.
\end{enumerate}
\item One factor of rank one.
\begin{enumerate}[label=(\arabic*)]
\item In bit-string form, if $P\succeq0$, $B\succ0$, $M\in\{P\otimes B,B\otimes P\}$ and
$\ffr B\le0$, then $\Sp Mn\varepsilon\le n$.
\item In subset form, let $p\in\C^2\setminus\{0\}$, $B\succ0$, $\Ext Bab$, $0<\varepsilon<1$ and
$(1-\varepsilon)b^2\le(1+\varepsilon)a^2$. For every $n\ge2$, if $M\in\{\vmv p\otimes B,B\otimes\vmv p\}$,
every $(H,w_0)$ has an $\varepsilon$-sparsifier $v$ with $\scard Hv\le n$, and some $H$ has
$\fl{n/2}\le\scard Hv$ for every $\varepsilon$-sparsifier $v$ of $(H,1)$.
\item In bit-string form, for $n\ge2$: if $P\succeq0$ has rank one, $B\succ0$ and
$M\in\{P\otimes B,B\otimes P\}$, then $\Nr Mn=n\le\Sp Mn\varepsilon$; if $\ffr B\le0$, then
$\Sp Mn\varepsilon=n$; and if $\ffr B>0$, then
$\fl{n/2}\,\clp{\cfr B(n\monus\fl{n/2})}\le\Sp Mn\varepsilon$.
\item In subset form, let $p\in\C^2\setminus\{0\}$, $B\succeq0$ with $B\ne0$, $\Ext Bab$,
$0<\varepsilon<1$ and $(1+\varepsilon)a^2<(1-\varepsilon)b^2$. For every $n\ge2$, if
$M\in\{\vmv p\otimes B,B\otimes\vmv p\}$, some $H$ has $x_0\fl{n/2}\fl{(n+1)/2}\le\scard Hv$ for
every $\varepsilon$-sparsifier $v$ of $(H,1)$.
\end{enumerate}
\item Two factors of rank one. In bit-string form, let $P,Q\succeq0$ have rank one.
\begin{enumerate}[label=(\arabic*)]
\item $\fl{n^2/4}\le\Nr{P\otimes Q}n$.
\item For $n\ge2$, $\Sp{P\otimes Q}n\varepsilon<4\Nr{P\otimes Q}n$.
\end{enumerate}
\item Singular interactions with entangled range. In subset form, if $M\succeq0$, $\det M=0$ and
$\EntR(M)$, there is $C\in\R$ such that for every $n\ge2$ and every $0<\varepsilon<1$: every $H$ has
an $\varepsilon$-sparsifier $v$ of $(H,1)$ with $\scard Hv\le Cn\ell^7/\varepsilon^2$; every $(H,w_0)$
has an $\varepsilon$-sparsifier $v$ with $\scard Hv\le Cn\ell^8/\varepsilon^2$; and some $H$ has
$\fl{n/2}\le\scard Hv$ for every $\varepsilon$-sparsifier $v$ of $(H,1)$.
\end{enumerate}
\end{theorem}

The upper bounds in (b)(2), (b)(4), (c)(1), (c)(2) and (c)(3) keep one positive edge in total, or
one positive edge from each nonempty row or column, as appropriate (\pref{prf:collapse}); the lower
bounds on sparsifier sizes test two extreme energies on a matching or a complete cut
(\cref{prop:matching}), and the values of $N$ and the bound $S<4N$ come from explicit non-redundant
sets (\pref{prf:counts}). Clause (a)(1) is proved in \pref{prf:range}, (b)(1) in
\pref{prf:fullrank}, and the upper bounds of (e) use one set of weights for all Schmidt summands on
a cut (\cref{sec:frames}, \pref{prf:return}).

For the zero matrix and for fewer than two sites both numbers vanish: for all $n$ and $\varepsilon\in\R$,
$\Nr0n=\Sp0n\varepsilon=0$; for every two-qubit $M$, $n<2$ and $\varepsilon\in\R$, $\Nr Mn=\Sp Mn\varepsilon=0$;
and for every two-qubit $M$, $n\in\N$, $\varepsilon\in\R$ and $w$ with $w_{ij}=0$ whenever $i\ne j$,
$\smin M\varepsilon w=0$.

The comparison with non-redundancy rests on the following equivalence for weights carried by a
non-redundant set (bit-string form).

\begin{lemma}\label{lem:isolating}
Let $M\succeq0$ be a two-qubit matrix, $n\in\N$, $\varepsilon\in\R$, $E\subseteq\nset n\times\nset n$
non-redundant, and $w,v\in\R^{\nset n\times\nset n}$ with $v_{ij}\ge0$ for all $i,j$ and
$w_{ij}=v_{ij}=0$ whenever $i\ne j$ and $(i,j)\notin E$. Then $v$ is an $\varepsilon$-sparsifier of
$w$ if and only if $(1-\varepsilon)w_{ij}\le v_{ij}\le(1+\varepsilon)w_{ij}$ for all $(i,j)\in E$.
\end{lemma}

For a two-qubit $M$ and $\varepsilon,d\in\R$, $\TT M\varepsilon$ holds if either $M\succ0$ and
$\varepsilon<\thr{\cond M}$, or there are $P,B$ of order two with $P\succeq0$, $\rank P=1$, $B\succ0$,
$M\in\{P\otimes B,B\otimes P\}$ and $\varepsilon<\thr{\cond B}$; and $\Sep M\varepsilon d$ holds if
either $M\succ0$, $\varepsilon<\thr{\cond M}$ and $d=\cfr M/3$, or there are such $P,B$ with
$\varepsilon<\thr{\cond B}$ and $d=2\cfr B/9$.

\begin{theorem}\label{thm:weighted}
Let $M\succeq0$ be a two-qubit matrix. Clauses \textup{(a)}--\textup{(e)} are in bit-string form,
\textup{(f)} and \textup{(g)} in subset form.
\begin{enumerate}[label=(\alph*)]
\item For all $n\in\N$ and $0\le\varepsilon<1$, $\Nr Mn\le\Sp Mn\varepsilon$.
\end{enumerate}
Let moreover $M\ne0$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $0<\varepsilon<1$. There is $C\in\R$ with $\Sp Mn\varepsilon\le C\ell^8\Nr Mn$ for all
$n\ge2$ if and only if $\TT M\varepsilon$ fails.
\item Let $0<\varepsilon<1$. If $\TT M\varepsilon$ holds, there is $d\in\R$ with $\Sep M\varepsilon d$,
$d>0$ and $dn\Nr Mn\le\Sp Mn\varepsilon$ for all $n\ge2$.
\item There is $C>0$ with $\Sp Mn\varepsilon\le C\ell^8\Nr Mn/\varepsilon^2$ for every
$0<\varepsilon<1$ for which $\TT M\varepsilon$ fails and every $n\ge2$.
\item If $0<\varepsilon<1$ and $\TT M\varepsilon$ holds, then for no $k\in\N$ and no $C\in\R$ does
$\Sp Mn\varepsilon\le C\ell^k\Nr Mn$ hold for all $n\ge2$.
\item Let $0<\varepsilon<1$. If $\BT M\varepsilon$ fails, there is $C\in\R$ such that for every
$n\ge2$ and every loopless $H\subseteq\nset n\times\nset n$ there are an $\varepsilon$-sparsifier $v$
of $(H,1)$ and a loopless non-redundant $H'\subseteq\nset n\times\nset n$ with
$\scard Hv\le C\ell^7\card{H'}$.
\item Let $0<\varepsilon<1$. If $\BT M\varepsilon$ holds, there is $c>0$ such that for every $n\ge2$
some loopless $H\subseteq\nset n\times\nset n$ satisfies $cn\card{H'}\le\scard Hv$ for every
$\varepsilon$-sparsifier $v$ of $(H,1)$ and every loopless non-redundant
$H'\subseteq\nset n\times\nset n$.
\end{enumerate}
\end{theorem}

\Cref{lem:isolating} and (a) are proved in \pref{prf:witnesses}; (b)--(e) compare the sizes of
\cref{thm:classification,thm:orders} with $\ell^8=o(n)$ (\pref{prf:weighted}), and (f), (g) pair each
bound of \cref{thm:classification} in subset form with an explicit non-redundant set or with a bound
on all of them (\pref{prf:unit}). In the product case the inequality of (c) also holds with
$6\cfr B/25$ in place of $d$: if $P\succeq0$ of order two has rank one, $B\succ0$ is of order two,
$M\in\{P\otimes B,B\otimes P\}$ and $0\le\varepsilon<\thr{\cond B}$, then
$(6\cfr B/25)n\Nr Mn\le\Sp Mn\varepsilon$ for all $n\ge2$, by \cref{thm:classification}(c)(3): for $n\ge5$ since
$6n^2\le25\fl{n/2}(n\monus\fl{n/2})$ and $0<\cfr B\le1$, and for $n\le4$ since
$(6\cfr B/25)n^2\le n\le\Sp Mn\varepsilon$.

\needspace{8\baselineskip}
\begin{corollary}\label{cor:projections}
Let $M$ be a two-qubit matrix with $M^2=M$, and $\varepsilon>0$.
\begin{enumerate}[label=(\alph*)]
\item Neither $\TT M\varepsilon$ nor $\BT M\varepsilon$ holds.
\item If moreover $M\succeq0$, $M\ne0$ and $\varepsilon<1$, there is $C\in\R$ with
$\Nr Mn\le\Sp Mn\varepsilon\le C\ell^8\Nr Mn$ for all $n\ge2$, and the conclusion of
\cref{thm:weighted}\textup{(f)} holds.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) A nonzero eigenvalue $c$ of an idempotent has $c^2=c$, so $c=1$; hence if $M\succ0$, then
$\lmin M=\lmax M=1$. If $M\in\{P\otimes B,B\otimes P\}$ with $B\succ0$ and $Pp=\mu p$, $\mu>0$,
$p\ne0$ (for $P$ of rank one, or $P=\vmv p$ and $\mu=p^*p$), and $By=\lambda y$, $y\ne0$, then
$p\otimes y$, respectively $y\otimes p$, is an eigenvector of $M$ for $\mu\lambda$, so $\mu\lambda=1$
for all eigenvalues $\lambda$ of $B$. Hence $\cond M=1$, respectively $\cond B=1$, and
$\varepsilon<\thr1=0$ fails; and the $a,b$ of $\BT M\varepsilon$ are equal, so that
$(1+\varepsilon)a^2<(1-\varepsilon)b^2$ fails. (b) By (a), use \cref{thm:weighted}(a),(b) and (f).
\end{proof}

The upper bounds rest on two comparison theorems for the exchange forms of \cref{def:exchange}.

\begin{theorem}\label{thm:biased}
For all $m,n\in\N$, every $s\colon\nset n\to\R$ with $1\le s_i\le(\sqrt{8/7})^m$ for all $i$, and all graph
weights $u,w$ with $\Lap u\preceq\Lap w$, in the subset form
\[
\Dop su\preceq146\,(128/49)^m\,\Dop sw .
\]
\end{theorem}

No factor below $K^4$ serves the fields with values in $[1,K]$: if $K\ge1$, $C\in\R$ and
$\Dop su\preceq C\,\Dop sw$ for all $n\in\N$, all $s\colon\nset n\to\R$ with $1\le s_i\le K$ for all
$i$ and all graph weights $u,w$ with $\Lap u\preceq\Lap w$, then $K^4\le C$. For $W>0$ take four sites,
$s=(K,1,1,K)$, $u=W$ on the pair $\{0,3\}$ and $w$ on the path $0,1,2,3$ with weights $W(W+2)$, $W+2$,
$W(W+2)$, so that $\Lap u\preceq\Lap w$; the state $\psi$ with $\psi(\nset4\setminus\{k\})=s_kz_k$,
$z=(0,0,1,1)$, and $\psi=0$ elsewhere has $\den s\psi ij=s_i^2s_j^2\abs{z_i-z_j}^2$ for $i\ne j$, so
$WK^4\le C(W+2)$ for every $W>0$.

The homogeneous case has constant $146$ (\pref{prf:homogeneous}); each factor $128/49$ widens the
field range by $\sqrt{8/7}$ through one random restriction of the sites, which in expectation
retains at least $49/64$ of the demand energy and increases the supply energy by at most a factor
of two (\pref{prf:elimination}, \pref{prf:biased}).

The second theorem returns to the interaction; part (b) gives one output for finitely many side
fields.

\begin{theorem}\label{thm:cuts}
\textup{(a)} Let $M\succeq0$ be a two-qubit matrix such that $M\ne P\otimes B$ and $M\ne B\otimes P$
for all $P,B\succeq0$ of order two with $\rank P=1$. There are $C,D>0$ such that \textup{(1)} and
\textup{(2)} hold for every $n\ge2$, every $0<\varepsilon<1$ and every $w$ with $w_{ij}\ge0$ and
$w_{ii}=0$ for all $i,j$, and \textup{(3)} holds:
\begin{enumerate}[label=(\arabic*)]
\item if $w$ is carried by a cut, then $\smin M\varepsilon w\le Cn\ell^7/\varepsilon^2$;
\item for all $\theta>0$ and $R\ge1$ with $\theta\le w_{ij}\le R\theta$ whenever $w_{ij}\ne0$, putting
$q=\nlog\flp R+1$,
\[
\smin M\varepsilon w\le2(\nlog n+1)Dn\ell^6q/\varepsilon^2,
\]
and, if $w$ is carried by a cut, $\smin M\varepsilon w\le D\card{\Vs w}\ell^6q/\varepsilon^2$;
\item for every $R\ge1$ there is $C_R>0$ with $\smin M\varepsilon w\le C_Rn\ell^7/\varepsilon^2$ for all
$n\ge2$, $0<\varepsilon<1$, $w$ with $w_{ij}\ge0$ and $w_{ii}=0$ for all $i,j$, and $\theta>0$ with
$\theta\le w_{ij}\le R\theta$ whenever $w_{ij}\ne0$; and there is $D'>0$ with
$\smin M\varepsilon w\le D'\card{\Vs w}\ell^6/\varepsilon^2$ for all $n\ge2$, $0<\varepsilon<1$ and
$w\in\{0,1\}^{\nset n\times\nset n}$ with zero diagonal carried by a cut.
\end{enumerate}
\textup{(b)} Let $K\ge1$, $m,n\in\N$ with $n\ge2$, $L\subseteq\nset n$, $\alpha,\beta\colon\nset m\to\R$
with $1\le\alpha_\nu\le K$ and $1\le\beta_\nu\le K$ for all $\nu$, $w$ with $w_{ij}\ge0$ for all
$i,j$ and with $i\in L$, $j\notin L$ whenever $w_{ij}\ne0$, and $0<\varepsilon<1$. Then, with the
constants $\Gc K$, $\Ac K$, $\Bc K$, $\Tc Km$, $\Dc Km$, $\Cc Km$ of \eqref{eq:cutconstants},
\begin{enumerate}[label=(\arabic*)]
\item $\Simul L\alpha\beta w\varepsilon{\Cc Km n\ell^7/\varepsilon^2}$ holds;
\item for all $\theta>0$ and $R\ge1$ with $\theta\le w_{ij}\le R\theta$ whenever $w_{ij}\ne0$,
$\Simul L\alpha\beta w\varepsilon{\Dc Km\card{\Vs w}\ell^6(\nlog\flp R+1)/\varepsilon^2}$ holds.
\end{enumerate}
\end{theorem}

Part (b)(2) applies \cref{prop:signedblock} on expanding blocks (\pref{prf:cutcost}), and (b)(1)
removes the weight ratio (\cref{prop:allweights}); the displayed constants are sufficient values.
Parts (a)(1) and (a)(2) follow (\pref{prf:return}) by writing $M$ as a sum of entangled summands
(\cref{prop:entangled}), passing to side fields by local frames (\cref{lem:frames}) and splitting a
support into at most $2(\nlog n+1)$ directed cuts, and (a)(3) follows from (a)(2)
(\pref{prf:ratios}).

The fields in (b) are constant on each side of the cut; one output for all fields in $[1,K]^n$
must keep many pairs of a complete cut. Let $K>1$, $\varepsilon<1$, $L\subseteq\nset n$,
$w_{ij}=1$ if $i\in L$ and $j\notin L$ and $w_{ij}=0$ otherwise, and $v\in\R^{\nset n\times\nset n}$
with $v_{ij}=0$ whenever $w_{ij}=0$. If
$(1-\varepsilon)\Qen sw\psi\le\Qen sv\psi\le(1+\varepsilon)\Qen sw\psi$ for all $\psi$ and all
$s\colon\nset n\to\R$ with $1\le s_k\le K$ for all $k$, then every $i\in L$ has $v_{ij}\ne0$ for at
least $(1-2\varepsilon/((1-\varepsilon)(K^2-1)))\card{\nset n\setminus L}$ indices $j$. The test is
the state supported on the configuration whose only empty site is $i$, first with $s\equiv1$ and
then with $s_j=K$ at the $j\notin L$ with $v_{ij}=0$.

\section{Exact cases and witnesses}\label{sec:tests}


\paragraph{Tensor-product identities}\label{prf:identities}
Let $M,A,B$ be two-qubit matrices, $r\in\R$ and $i,j\in\nset n$. Grouped by the bits outside
$\{i,j\}$, $\Mloc Mij$ is a principal submatrix of $M\otimes I$ in both forms, and summing first over
the bits of the pair leaves the outside factors of a product vector unchanged, their squared moduli
multiplying site by site. This gives the following identities.
(a) If $M\succeq0$, then $\Mloc Mij\succeq0$ in the bit-string form, and in the subset form if
$i\ne j$. Let $i\ne j$. If $A\preceq B$, then $\Mloc Aij\preceq\Mloc Bij$ in the subset form; if
$M-rI\succeq0$ ($rI-M\succeq0$), then $\Mloc Mij-rI\succeq0$ ($rI-\Mloc Mij\succeq0$) in the
bit-string form.
(b) If $i\ne j$, $\varphi\colon\nset n\to\C^2$ and $\Phi(x)=\prod_k\varphi_k(x_k)$, then
$\Phi^*\Mloc Mij\Phi=(\varphi_i\otimes\varphi_j)^*M(\varphi_i\otimes\varphi_j)\prod_{k\ne i,j}\varphi_k^*\varphi_k$.
(c) If $\chi\colon\nset h\to\C^{\{0,1\}^2}$, $\Psi(x)=\prod_{s}\chi_s(x_{2s},x_{2s+1})$ and
$\chi_t^*\chi_t=1$, then $\Psi^*\Mloc M{2t}{2t+1}\Psi=(\chi_t^*M\chi_t)\,\Psi^*\Psi$, the other factors
of the matching being arbitrary; for odd $n$ the last site is not used and contributes a factor two
to both sides. If $\chi_s^*\chi_s=1$ for all $s$, a nonzero coordinate of each $\chi_s$ gives
$\Psi\ne0$.
(d) In the subset form let $i\ne j$, $\chi\in\C^{\{0,1\}^2}$, $g\colon\Cfg n\to\C$ and
$\Upsilon(U)=\chi(\bit Ui,\bit Uj)g(U\setminus\{i,j\})$. Then
$(\chi^*\chi)\re(\Upsilon^*\Mloc Mij\Upsilon)=\re(\chi^*M\chi)\Upsilon^*\Upsilon$.

\paragraph{Isolating vectors}\label{prf:witnesses}
Proof of \cref{lem:isolating} and \cref{thm:weighted}(a). Let $M\succeq0$. Every sparsifier has at
most $n(n-1)$ nonzero off-diagonal entries. For nonnegative $w$ and $\varepsilon\ge0$ the set of
$\varepsilon$-sparsifiers of $w$ is nonempty because it contains $w$, both differences being
$\varepsilon\hamB Mw$; so if every $\varepsilon$-sparsifier $w'$ of one such $w$ has
$\scount{w'}\ge m$, then $m\le\smin M\varepsilon w\le\Sp Mn\varepsilon\le n(n-1)$. Likewise
$\Nr Mn\le m$ if every non-redundant set has at most $m$ pairs. Let $E,w,v$ be as in
\cref{lem:isolating} and $e=(i,j)\in E$. If $v$ sparsifies $w$, then
$\gs ME\subsetneq\gs M{E\setminus\{e\}}$ gives $\psi\in\gs M{E\setminus\{e\}}$ with
$\Mloc Mij\psi\ne0$; the energies of $\psi$ are $w_{ij}q$ and $v_{ij}q$ with
$q=\psi^*\Mloc Mij\psi>0$, as $\Mloc Mij\succeq0$ (\pref{prf:identities}, (a)), and the sandwich
divided by $q$ is the scalar test. Conversely the scalar test, which extends trivially to
off-diagonal pairs outside $E$, forces $v_{ij}=0$ wherever $i\ne j$ and $w_{ij}=0$, and writes both
differences as $\sum_{i\ne j}t_{ij}\Mloc Mij$ with $t_{ij}\ge0$, for every real $\varepsilon$. For
\cref{thm:weighted}(a) let $0\le\varepsilon<1$ and $w$ the indicator of a non-redundant $F$: every
$\varepsilon$-sparsifier has $v_e\ge1-\varepsilon>0$ on $F$, so $\card F\le\Sp Mn\varepsilon$ and
$\Nr Mn\le\Sp Mn\varepsilon$.

\paragraph{The range alternative}\label{prf:range}
Proof of \cref{thm:classification}(a)(1). Write $R(z)=(z_{(a,b)})_{a,b}$. As
$R((A\otimes C)z)=AR(z)C^{\mathsf T}$ and $\det\vmv p=0$, products have $\det R(Mz)=0$ for all $z$,
so $\EntR(M)$ excludes $\LP(M)$ and $\RP(M)$. Let $M\succeq0$ be nonzero and not positive definite,
so $\det M=0$, and suppose $\det R(Mz)=0$ for all $z$, as otherwise $\EntR(M)$. Fix $R(Mz_0)=uv^{\mathsf T}\ne0$. For
$Y=R(Mz)$, $\det(uv^{\mathsf T}+Y)=\det Y=0$ kills
$m=u_1v_1Y_{00}-u_1v_0Y_{01}-u_0v_1Y_{10}+u_0v_0Y_{11}$, and identities such as
$(u_1Y_{00}-u_0Y_{10})(Y_{00}v_1-Y_{01}v_0)=Y_{00}m-u_0v_0\det Y$ show that the columns of $Y$ are
proportional to $u$ or its rows to $v^{\mathsf T}$. Both conditions are linear in $z$, so one holds for all
$z$, as otherwise a sum violates both. For columns, $M_{(a,b),c}u_k=u_aM_{(k,b),c}$, and with $u_k\ne0$
and Hermiticity $M=\vmv u\otimes B$ for the compression
$B=\abs{u_k}^{-2}(M_{(k,b),(k,b')})_{b,b'}\succeq0$, $B\ne0$; rows give $\RP(M)$.

\paragraph{One edge per group}\label{prf:collapse}
Proof of \cref{thm:classification}(b)(2), (c)(2) and of the upper bounds in
\cref{thm:classification}(b)(4), (c)(1), (c)(3). Let $S\succeq0$ and $a,b>0$ with
$aS\preceq X_T\preceq bS$ for every member $T$ of a group of terms. Suppose $0\le\varepsilon<1$ and
the input weights in the group are nonnegative, with sum $W>0$. Choose any member $T$ having
positive input weight. Since $aS\preceq X_T\preceq bS$, assigning it weight $(1-\varepsilon)Wb/a$
gives the lower sandwich, and it gives the upper sandwich when
$(1-\varepsilon)b^2\le(1+\varepsilon)a^2$; a group of zero mass keeps nothing. For $M\succ0$ take
one group and $S=I$ (\pref{prf:identities}, (a); the extreme eigenvalues of a Hermitian matrix are
attained, and $0<a\le b$ if $M\succ0$ and $\Ext Mab$): in the bit-string form one positive edge of
weight $(1-\varepsilon)\lmax M\tw w/\lmin M$, and $\sglw 011$ needs one edge. For $\vmv p\otimes B$
group by the first site with $S$ the placement of $\vmv p$, for $B\otimes\vmv p$ by the second. In
the bit-string form $\hamB{P\otimes B}w=\sum_iP_iR_i$ with $R_i=\sum_{j\ne i}w_{ij}B_j$ for the
placements $P_i,B_j$; as $P_iY\succeq0$ for $Y\succeq0$ commuting with the operators at $i$, each
row is treated separately for every $P\succeq0$, and transposing $w$ keeps $\scount w$ and exchanges
the factors.

\begin{lemma}\label{lem:facts}
Let $\iota$ be a finite set.
\begin{enumerate}[label=(\roman*)]
\item For Hermitian $\iota\times\iota$ matrices $A,B$,
$\re\tr e^{A+B}\le\re\tr(e^Ae^B)$.
\item Let $G$ be a finite set, $p\colon G\to[0,\infty)$ with $\sum_{e\in G}p_e=1$, $K>0$, and
$(Y_e)_{e\in G}$ complex $\iota\times\iota$ matrices with $0\preceq Y_e\preceq KI$ and
$\sum_{e\in G}p_eY_e=I$. If $0<\varepsilon<1$, $N\in\N$ and
$2\card\iota\exp(-N\varepsilon^2/(4K))<1$, there is $s\colon\nset N\to G$ with
$(1-\varepsilon)NI\preceq\sum_{k}Y_{s_k}\preceq(1+\varepsilon)NI$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By induction on $k$, $\re\tr\bigl((e^{2^{-k}A}e^{2^{-k}B})^{2^k}\bigr)\le\re\tr(e^Ae^B)$, and the left side tends to $\re\tr e^{A+B}$ by the Lie product formula. The step is $\re\tr((XY)^{2m})\le\re\tr((X^2Y^2)^m)$, $m\ge1$, for exponentials $X,Y$ of Hermitian matrices: $XY$ is similar to $X^{1/2}YX^{1/2}\succeq0$, whose eigenvalues $\lambda_k$ are the diagonal entries of $XY$ in an orthonormal basis $(f_k)$ that triangularises it, so $\lambda_k^{2m}\le\ip{f_k}{YX^2Yf_k}^m\le\ip{f_k}{(YX^2Y)^mf_k}$, and $\tr(YX^2Y)^m=\tr(X^2Y^2)^m$. (ii) This is a form of the matrix Chernoff inequality, which Tropp states for sums
of independent random Hermitian matrices with eigenvalues in $[0,L]$
\cite[Theorem~5.1.1, p.~60]{Tropp}. Here, with $\theta=\varepsilon/(2K)$ and $\Sigma$ the sum of the
independent draws made so far, (i), the chord bound
$e^{\pm\theta Y}\preceq I+K^{-1}(e^{\pm\theta K}-1)Y$ and $e^x\le1+x+x^2$ for $\abs x\le1$ at
$x=\pm\varepsilon/2$ bound the average of
$e^{-\theta(1+\varepsilon)N}\re\tr e^{\theta\Sigma}+e^{\theta(1-\varepsilon)N}\re\tr e^{-\theta\Sigma}$
over all samples by $2\card\iota e^{-N\varepsilon^2/(4K)}<1$, and a sample where it is below $1$ has
no eigenvalue of $\Sigma$ outside $[(1-\varepsilon)N,(1+\varepsilon)N]$.
\end{proof}

\paragraph{The full-rank bound}\label{prf:fullrank}
Proof of \cref{thm:classification}(b)(1). Let $W=\sum_{e\in H}w_0(e)$. If $W=0$, then $v=0$ works.
Otherwise $A=\hamS MH{w_0}$ has $aWI\preceq A\preceq bWI$ by $\Ext Mab$, \pref{prf:identities}, (a),
and $\Mloc Iij=I$, with $0<a\le b$; so $A\succ0$, and there are $C,B$ with $C^*AC=I$ and $CB=I$,
hence $B^*B=A$ and $CC^*=A^{-1}\preceq(aW)^{-1}I$. Draw $e\in H$ with probability $w_0(e)/W$ and put
$Y_e=WC^*\Mloc M{e_1}{e_2}C$. Then $Y_e\succeq0$, $Y_e\preceq bWC^*C\preceq(b/a)I$, as $C^*C$ and
$CC^*$ have the same eigenvalues, and the mean of $Y_e$ is $C^*AC=I$. For
$N=\flp{4\ln2\,(b/a)(n+1)/\varepsilon^2}+1$, $2\cdot2^ne^{-N\varepsilon^2a/(4b)}<1$ as
$N\varepsilon^2a/(4b)>(n+1)\ln2$, and \cref{lem:facts}(ii) in dimension $2^n$ gives $s\colon\nset N\to H$;
conjugating $(1-\varepsilon)NI\preceq\sum_kY_{s_k}\preceq(1+\varepsilon)NI$ by $B$ shows that
$v(e)=(W/N)\card{\{k:s_k=e\}}$ is an $\varepsilon$-sparsifier of $(H,w_0)$ with $\scard Hv\le N$.

Let $w^{\mathrm m}_{ij}=1$ if $i$ is even and $j=i+1$, $w^{\mathrm c}_{ij}=1$ if $i<h\le j$, and both
be $0$ otherwise.

\begin{proposition}\label{prop:matching}
Let $M$ be a two-qubit matrix, $\varepsilon,\alpha,\beta\in\R$,
$f=(1-\varepsilon)\beta^2-(1+\varepsilon)\alpha^2$ and $c=f/(f+2\varepsilon\alpha\beta)$.
\begin{enumerate}[label=(\alph*)]
\item If $\varepsilon\ge0$, $u,v\in\C^{\{0,1\}^2}$, $u^*u=v^*v=1$, $u^*Mu=\alpha\ge0$, $v^*Mv=\beta>0$ and $f\ge0$, then
$fh\le(f+2\varepsilon\alpha\beta)\scount{w'}$ for every $\varepsilon$-sparsifier $w'$ of
$w^{\mathrm m}$.
\item If $\varepsilon<1$, $x,y\in\C^{\{0,1\}^2}$, $x^*x=y^*y=1$, $x^*Mx=0$ and $y^*My=\beta>0$, then $h\le\scount{w'}$ for
every $\varepsilon$-sparsifier $w'$ of $w^{\mathrm m}$.
\item Let $P,B$ be $2\times2$ matrices and $p,q,u,v\in\C^2$ unit vectors with $p^*Pp=\mu>0$,
$q^*Pq=0$, $u^*Bu=\alpha\ge0$, $v^*Bv=\beta>0$, $\varepsilon\ge0$ and $f>0$. Every $\varepsilon$-sparsifier $w'$ of
$w^{\mathrm c}$ for $P\otimes B$ has $c\fl{n^2/4}\le\scount{w'}$ and $h\clp{ck}\le\scount{w'}$.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode
\paragraph{Two opposite energies}\label{prf:two-energies}
Let $z_j\ge0$ for $r$ indices, $s$ of them positive, $Z=\sum_jz_j$, $0\le a$, $0<b$, and
\[
(1-\varepsilon)(as+b(r-s))\le aZ,\qquad bZ\le(1+\varepsilon)(bs+a(r-s)).
\]
Multiplying by $b$ and by $a$ and comparing through $abZ$ gives $f(r-s)\le2\varepsilon abs$, so
$fr\le(f+2\varepsilon ab)s$ for $f=(1-\varepsilon)b^2-(1+\varepsilon)a^2$, without dividing by $a$.
Both inequalities follow from $(1-\varepsilon)\sum_je_j\le\sum_jz_je_j\le(1+\varepsilon)\sum_je_j$
for the choices $e_j\in\{a,b\}$ that put the first value on the positive coordinates and the second
on the remaining ones, and then interchange the two roles; the two values may coincide.

For (a) let $\chi_t\in\{u,v\}$ in \pref{prf:identities}, (c), with energy $e_t\in\{\alpha,\beta\}$.
Both $w^{\mathrm m}$ and $w'$ vanish off the matching among off-diagonal pairs, and the diagonal of
$w'$ does not enter $\hamB M{w'}$, so the two energies of $\Psi$ are $(\sum_te_t)\Psi^*\Psi$ and
$(\sum_tw'_{2t,2t+1}e_t)\Psi^*\Psi$ with $\Psi^*\Psi>0$: this is the test with $z_t=w'_{2t,2t+1}$,
and $s\le\scount{w'}$, $f+2\varepsilon\alpha\beta\ge0$. For (b) let $\chi_{t_0}=y$ and $\chi_t=x$
otherwise; the lower sandwich $(1-\varepsilon)\beta\le w'_{2t_0,2t_0+1}\beta$ makes every matching
entry positive. For (c) fix $i_0<h$ and take $\Phi$ of \pref{prf:identities}, (b), with $p$ at
$i_0$, $q$ at the other $i<h$ and $u$ or $v$ at each $j\ge h$. As
$(\varphi_i\otimes\varphi_j)^*(P\otimes B)(\varphi_i\otimes\varphi_j)=(\varphi_i^*P\varphi_i)(\varphi_j^*B\varphi_j)$,
only the row of $i_0$ is seen, with energies $\mu\sum_je_j$ and $\mu\sum_jw'_{i_0j}e_j$,
$e_j\in\{\alpha,\beta\}$, and the test gives $fk\le(f+2\varepsilon\alpha\beta)s_{i_0}$ for the
number $s_{i_0}$ of positive $w'_{i_0j}$. Sum over $i_0$ using $hk=\fl{n^2/4}$, or first round each
row to $s_{i_0}\ge\clp{ck}$.
\end{proof}

\paragraph{Lower bounds}
Proof of \cref{thm:classification}(b)(3), (c)(4), the lower bound of (c)(2) and the lower bounds in
\cref{thm:classification}(b)(4), (c)(3). By \pref{prf:witnesses} one input suffices. The extreme
eigenvalues of a Hermitian matrix are attained, so with unit eigenvectors for $\lmin M,\lmax M$,
\cref{prop:matching}(a) gives $\clp{\cfr Mh}\le\Sp Mn\varepsilon$ for $M\succ0$, $\ffr M>0$ and
$\varepsilon\ge0$. A rank-one $P\succeq0$ of order two has unit vectors $p,q$ with $Pp=\mu p$,
$\mu>0$, and $Pq=0$; with them \cref{prop:matching}(c) gives
$\clp{\cfr B\fl{n^2/4}}\le\Sp{P\otimes B}n\varepsilon$ and $h\clp{\cfr Bk}\le\Sp{P\otimes B}n\varepsilon$
for $P\succeq0$ of rank one, $0\ne B\succeq0$ and $\ffr B>0$, and transposition treats $B\otimes P$.
In the subset form the same tests, from \pref{prf:identities}, (d), with $p/\nrm p$ and
$(\bar p_1,-\bar p_0)/\nrm p$ at the sources for $P=\vmv p$, give the real bounds $x_0h$ and
$x_0h\fl{(n+1)/2}$ of (b)(3), (c)(4), including $a=0$. For nonzero singular $M\succeq0$, choose a
unit kernel vector and a unit eigenvector with positive eigenvalue and apply the test of
\cref{prop:matching}(b): for $\varepsilon<1$ a unit-weight $\varepsilon$-sparsifier on the matching
keeps all $h$ pairs. The matrices $\vmv p\otimes B$ and $B\otimes\vmv p$ are of this kind, which
gives the lower bound of (c)(2).

\paragraph{Non-redundant sets}\label{prf:counts}
Proof of \cref{thm:classification}(a)(2), (b)(4), (c)(3), (d)(1) and (d)(2). For $M\succeq0$,
$M\ne0$, not positive definite, each matching pair is the only one not annihilating its vector of
\cref{prop:matching}(b), with $Mx=0$, so $\Nr Mn\ge h$; for two rank-one factors the product vector
with $p$ at $i_0<h$, $p'$ at $j_0\ge h$ and kernel vectors elsewhere isolates $(i_0,j_0)$ in
$\nset h\times(\nset n\setminus\nset h)$, and $hk=\fl{n^2/4}$. Let $n\ge2$. For $M\succ0$ every
$\Mloc Mij$ is injective, so every nonempty set has ground space $\{0\}$ and $\Nr Mn=1$. For
$P\otimes B$ with $P$ of rank one and $B\succ0$, $\Mloc{(P\otimes B)}ij\psi=0$ if and only if
$P_i\psi=0$, so pairs with a common first site have the same kernel and $\Nr{P\otimes B}n\le n$; the
cycle $(i,i+1\bmod n)$, for $n=2$ the pairs $(0,1),(1,0)$, attains $n$ with $p$ at the controlling
site and $q$ elsewhere, and exchanging the sites of every pair treats $B\otimes P$. Then
$n=\Nr Mn\le\Sp Mn\varepsilon$ for $M\in\{P\otimes B,B\otimes P\}$ by \pref{prf:witnesses}, with
equality for $\ffr B\le0$ by \pref{prf:collapse}, and
$\Sp{P\otimes Q}n\varepsilon\le n(n-1)<4\fl{n^2/4}\le4\Nr{P\otimes Q}n$ for $n\ge2$.

\paragraph{The weighted criterion}\label{prf:weighted}
Proof of \cref{thm:weighted}(b)--(e). Two-level clause numbers such as (b)(4) refer to
\cref{thm:classification}, and for $X\succ0$, $\thr{\cond X}\le\varepsilon$ if and only if
$\ffr X\le0$ (proof of \cref{thm:orders}). (c) If $M\succ0$ and $\varepsilon<\thr{\cond M}$, then
$\ffr M>0$ and $\lmin M,\lmax M>0$, so $d=\cfr M/3>0$ satisfies $\Sep M\varepsilon d$; (b)(4) gives
$\Nr Mn=1$ and, for $n\ge2$, $\cfr M\fl{n/2}\le\Sp Mn\varepsilon$; $n\le3\fl{n/2}$. If
$M\in\{P\otimes B,B\otimes P\}$ with $P\succeq0$ of rank one, $B\succ0$ and
$\varepsilon<\thr{\cond B}$, take $d=2\cfr B/9>0$ likewise. Both orders have the same
$\Sp Mn\varepsilon$ and $\Nr Mn$; $\Nr Mn=n$ by (c)(3), $\cfr B\fl{n^2/4}\le\Sp Mn\varepsilon$ by
\cref{prop:matching}, and $2n^2\le9\fl{n^2/4}$ ($4\fl{n^2/4}$ is $n^2$ or $n^2-1$ by parity, and
$n\ge3$ if $n$ is odd). In both cases $dn\Nr Mn\le\Sp Mn\varepsilon$.

(b) Suppose $\TT M\varepsilon$, $d$ as in (c), and $\Sp Mn\varepsilon\le C\ell^8\Nr Mn$ for all
$n\ge2$. As $\ell^8/n\to0$, some $n\ge2$ has $C\ell^8<dn$; since $\{(0,1)\}$ is non-redundant,
$\Nr Mn\ge1$ and $\Sp Mn\varepsilon\le C\ell^8\Nr Mn<dn\Nr Mn\le\Sp Mn\varepsilon$. Conversely let
$\TT M\varepsilon$ fail and $n\ge2$, so $\ell>1$. If $M\succ0$, then $\thr{\cond M}\le\varepsilon$,
so $\ffr M\le0$ and $\Sp Mn\varepsilon=\Nr Mn=1$ by (b)(4): take $C=1$. If
$M\in\{P\otimes B,B\otimes P\}$ with $P,B\succeq0$, $\rank P=1$, then $B\ne0$; for $B\succ0$,
$\ffr B\le0$ and $\Sp Mn\varepsilon\le n=\Nr Mn$ by (c)(1), (c)(3), so $C=1$; otherwise $B$ is a
nonzero singular matrix of order two, hence of rank one, and $\Sp Mn\varepsilon<4\Nr Mn$ by (d)(2),
so $C=4$. In the remaining case \cref{thm:orders}(d) gives $C_M$ with
$\Sp Mn\varepsilon\le C_Mn\ell^8/\varepsilon^2$, and $n\le3\fl{n/2}\le3\Nr Mn$ by (a)(2): take
$C=3C_M/\varepsilon^2$.

(d) If $M\succ0$ or $M$ is a product as in \cref{thm:orders}(b), (c), the cases above give
$\Sp Mn\varepsilon\le4\Nr Mn$ whenever $\TT M\varepsilon$ fails, so $C=4$ works as
$\ell^8\ge1\ge\varepsilon^2$. Otherwise \cref{thm:orders}(d) gives $C'>0$ independent of
$\varepsilon$, and $n\le3\Nr Mn$ gives $C=3C'$. (e) Argue as in (b) with $\ell^k$ in place of
$\ell^8$.

\paragraph{Unit weights}\label{prf:unit}
Proof of \cref{thm:weighted}(f), (g). Let $n\ge2$, so $\ell^7\ge1$; two-level clause numbers refer
to \cref{thm:classification}, and (a)(1) gives the cases. (f) As $\BT M\varepsilon$ fails, (b)(2) and
(c)(2) apply. If $M\succ0$ with $\Ext Mab$, (b)(2) gives $\scard Hv\le1$ and $H'=\{(0,1)\}$ is
non-redundant: $C=1$. If $M\in\{\vmv p\otimes B,B\otimes\vmv p\}$ with $B\succ0$, (c)(2) gives
$\scard Hv\le n$, and the matching $H'=\{(2t,2t+1):t<\fl{n/2}\}$ is non-redundant as in
\pref{prf:counts}, by \cref{rem:supports}(b); with $n\le3\fl{n/2}$, $C=3$. If $B$ is singular, the
indicator of $H$ is an $\varepsilon$-sparsifier of $(H,1)$ of size $\card H\le n(n-1)$,
$H'=\{i<\fl{n/2}\}\times\{j\ge\fl{n/2}\}$ is non-redundant likewise, and
$n(n-1)<4\fl{n/2}\fl{(n+1)/2}$ gives $C=4$. If $\det M=0$ and $\EntR(M)$, the unit bound of \cref{thm:classification}(e)
with constant $C'$, the matching and $n\le3\fl{n/2}$ give $C=3\max(C',0)/\varepsilon^2$. (g) Let
$x_0>0$ be as in \cref{thm:classification} for the $a,b$ of $\BT M\varepsilon$. If $M\succ0$,
non-redundant sets have at most one element (\pref{prf:counts}, \cref{rem:supports}(b)), and the $H$
of (b)(3) gives $(x_0/3)n\card{H'}\le x_0\fl{n/2}\le\scard Hv$. For the products,
$\card{H'}\le n$, and the $H$ of (c)(4) with $2n^2\le9\fl{n/2}\fl{(n+1)/2}$ gives $c=2x_0/9$.

\section{Reduction to biased exchange}\label{sec:frames}


The frames of \cref{lem:frames} are built from vectors with invertible reshape, and
\cref{prop:entangled} writes $M$ as a sum of outer products of such vectors by reserving an
entangled direction. Each summand is then brought to one normal form by a unitary on each side of a cut, and one output that preserves the side-field
forms of all summands for all states preserves $M$ (\cref{lem:frames}). For $x\in\C^{\{0,1\}^2}$ let $R(x)=(x_{(a,b)})_{a,b\in\{0,1\}}$, and let
$y_{\alpha,\beta}\in\C^{\{0,1\}^2}$ have entries $\alpha$ at $(1,0)$, $-\beta$ at $(0,1)$ and $0$
elsewhere.

\begin{proposition}\label{prop:entangled}
Let $M\succeq0$ be a two-qubit matrix.
\begin{enumerate}[label=(\alph*)]
\item If $\EntR(M)$, there are $a_k\in\C^{\{0,1\}^2}$, $k\in\{0,1\}^2\times\{0,1\}$, with
$\det R(a_k)\ne0$ for all $k$ and $M=\sum_ka_ka_k^*$.
\item Suppose $M\ne0$ and there are no $2\times2$ matrices $P,B\succeq0$ with $\rank P=1$ and
$M\in\{P\otimes B,B\otimes P\}$. Then there are $x$ with $\det R(x)\ne0$ and $c>0$ with
$M-c\,xx^*\succeq0$, and there are $m\in\N$ and $u_0,\dots,u_{m-1}$ with $\det R(u_\nu)\ne0$ for
all $\nu$ and $M=\sum_\nu u_\nu u_\nu^*$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $p,x\in\C^{\{0,1\}^2}$, $t\in\C$ and $\gamma=p_{00}x_{11}+x_{00}p_{11}-p_{01}x_{10}-x_{01}p_{10}$,
\[
\det R(p+tx)=\det R(x)\,t^2+\gamma t+\det R(p),\qquad
\det R(tp-x)=\det R(p)\,t^2-\gamma t+\det R(x),
\]
and $\det R(cx)=c^2\det R(x)$.

(a) Take $z$ with $\det R(Mz)\ne0$; then $u=Mz\ne0$, so $r=z^*Mz>0$. For every $v$,
$q=rv-(z^*Mv)z$ has $q^*Mq=r(r\,v^*Mv-\abs{u^*v}^2)\ge0$; hence $rM-uu^*\succeq0$, and
$rM-uu^*=\sum_k\mu_ke_ke_k^*$ over its four eigenpairs. With $F_k=(\mu_k/r)^{1/2}e_k$ and
$g=(4r)^{-1/2}u$, $M=\sum_k(F_kF_k^*+gg^*)$ and $\det R(g)\ne0$. The product of
$\det R(F_k+tg)$ and $\det R(tF_k-g)$ is a polynomial in $t$ of degree at most four, nonzero since
the first factor has leading and the second constant coefficient $\det R(g)$; so some
$t_k\in\{0,\dots,4\}$ is a root of neither. As
$(F+tg)(F+tg)^*+(tF-g)(tF-g)^*=(1+t^2)(FF^*+gg^*)$ for real $t$, the vectors
$(1+t_k^2)^{-1/2}(F_k+t_kg)$ and $(1+t_k^2)^{-1/2}(t_kF_k-g)$ satisfy (a).

(b) If $\det R(My)=0$ for all $y$, the argument of \pref{prf:range} from ``Fix $R(Mz_0)$'' on, which
uses only $M\succeq0$ and $M\ne0$, gives $P,B$ that the hypothesis excludes; so $x=My$ has $\det R(x)\ne0$ for some $y$. Write $M=A^*A$, $w=Ay\ne0$,
$r=w^*w$ and $Q=I-ww^*/r$; then $Q=Q^*=Q^2$ and, as $x=A^*w$, $(QA)^*(QA)=M-r^{-1}xx^*$, so $c=1/r$.
For the decomposition reserve $\frac c2xx^*$: $M-\frac c2xx^*\succeq0$ is a sum of outer products
$f_kf_k^*$ over its eigenpairs, and the vectors $2^{-1/2}(f_k\pm t_kx)$, with
$t_k\in(0,(c/16)^{1/2})$ outside the finitely many real roots of $\det R(f_k\pm tx)$, together with
$\rho^{1/2}x$, $\rho=\frac c2-\sum_kt_k^2\ge\frac c4$, have invertible reshapes and outer products
summing to $M$, since $\frac12(f+tx)(f+tx)^*+\frac12(f-tx)(f-tx)^*=ff^*+t^2xx^*$.
\end{proof}

\begin{lemma}\label{lem:frames}
Let $u\in\C^{\{0,1\}^2}$.
\begin{enumerate}[label=(\alph*)]
\item Let $\det R(u)\ne0$. There are $2\times2$ matrices $V,W$ with $VV^*=WW^*=I$ and $\sigma>0$,
$\alpha,\beta\ge1$ with $(V\otimes W)(\sigma y_{\alpha,\beta})=u$. There are also $2\times2$ matrices
$U,V$ with $UU^*=U^*U=VV^*=V^*V=I$ and $a,b>0$ with $(U\otimes V)u=-y_{a,b}$.
\item Let $m,n\in\N$; for $\nu\in\nset m$ let $u_\nu$, $U_\nu,V_\nu$, $a_\nu,b_\nu$ satisfy the
second conclusion of (a) in place of $u,U,V,a,b$, let $\mu_\nu\ne0$ be real, and let
$M=\sum_\nu u_\nu u_\nu^*$. Let $L\subseteq\nset n$, $\varepsilon\in\R$ and
$v,v'\in\R^{\nset n\times\nset n}$, $v,v'\ge0$, with $i\in L$, $j\notin L$ whenever
$v_{ij}\ne0$, and $v'_{ij}=0$ whenever $v_{ij}=0$. If
$(1-\varepsilon)\Qen rv\psi\le\Qen r{v'}\psi\le(1+\varepsilon)\Qen rv\psi$ for all $\nu$ and
$\psi$, where $r=\side L{a_\nu/\mu_\nu}{b_\nu/\mu_\nu}$, then
$(1-\varepsilon)\hamB Mv\preceq\hamB M{v'}\preceq(1+\varepsilon)\hamB Mv$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $X=R(u)$; note $R((S\otimes T)y)=S\,R(y)\,T^{\mathsf T}$.

(a) As $\abs{\det X}^2\ne0$, $XX^*=PD^2P^*$ with $PP^*=I$ and $D=\diag(\sigma_0,\sigma_1)$,
$\sigma_0,\sigma_1>0$; then $Q=D^{-1}P^*X$ has $QQ^*=I$ and $X=PDQ$. Put
$\sigma=\min(\sigma_0,\sigma_1)$, $\alpha=\sigma_0/\sigma$, $\beta=\sigma_1/\sigma$. With
$E=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ and $F=\diag(1,-1)$,
$E\,R(\sigma y_{\alpha,\beta})F=D$, so $V=PE$ and $W=(FQ)^{\mathsf T}$ give the first conclusion. For
the second let $J=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$, $U=JP^*$ and
$V=\bar Q$, the entrywise conjugate, so that $V^{\mathsf T}=Q^*$; then
$R((U\otimes V)u)=JP^*PDQQ^*=JD=R(-y_{\sigma_0,\sigma_1})$.

(b) Both Hamiltonians are positive semidefinite, so it suffices to compare their forms at every
$\psi$, and $\hamB Mw=\sum_\nu\hamB{u_\nu u_\nu^*}w$. Fix $\nu$, put $S_k=U_\nu$ for $k\in L$ and
$S_k=V_\nu$ otherwise, and let $G_\nu$ have entry $\prod_k(S_k)_{x_kx'_k}$ at $(x,x')\in(\Bits n)^2$.
For a two-qubit $N$ and $i\ne j$, $\Mloc Nij=G_\nu^*\Mloc{N'}ijG_\nu$ with
$N'=(S_i\otimes S_j)N(S_i\otimes S_j)^*$, as $G_\nu$ is unitary and its factor off $\{i,j\}$
commutes with $\Mloc Nij$. If $w_{ij}\ne0$ for $w\in\{v,v'\}$, then $i\in L$, $j\notin L$, and
$N=u_\nu u_\nu^*$ gives $N'=y_{a_\nu,b_\nu}y_{a_\nu,b_\nu}^*$. As
$\phi^*\Mloc{(zz^*)}ij\phi=\den s\phi ij$ for $z=y_{s_i,s_j}$ and $i\ne j$, the form of
$\hamB{u_\nu u_\nu^*}w$ at $\psi$ is $\Qen sw{G_\nu\psi}$ with $s=\side L{a_\nu}{b_\nu}=\mu_\nu r$,
that is $\mu_\nu^2\Qen rw{G_\nu\psi}$. Hence
\[
\psi^*\bigl(\hamB M{v'}-(1-\varepsilon)\hamB Mv\bigr)\psi
=\sum_\nu\mu_\nu^2\bigl(\Qen r{v'}{G_\nu\psi}-(1-\varepsilon)\Qen rv{G_\nu\psi}\bigr)\ge0,
\]
and likewise for the upper bound.
\end{proof}

\section{Comparison in a bounded field}\label{sec:bias}


This section proves \cref{thm:biased} and \cref{lem:energy}. One random restriction of the sites
lowers the upper bound of the field from $c\sqrt{8/7}$ to $c$: the field at site $i$ is divided by
$\min(s'_i,\sqrt{8/7})$, and the elimination of the discarded sites costs at most a factor two on
average.

For $\psi\colon\Cfg n\to\C$ and $s\colon\nset n\to\R$ we write
$\den s\psi ij=\sum_{U\subseteq\nset n\setminus\{i,j\}}\abs{s_i\psi(U\cup\{i\})-s_j\psi(U\cup\{j\})}^2$,
so that $\den s\psi ii=0$. For $u\colon\nset n\times\nset n\to\R$ and $f\in\R^n$ put
$E_u(f)=\sum_{x,y}u_{xy}(f_x-f_y)^2$ and $\deg_u(k)=\sum_ju_{kj}$; sums over $x,y$ run over all
ordered pairs.

\begin{lemma}\label{lem:graphforms}
Let $u,w$ be graph weights on $\nset n$.
\begin{enumerate}[label=(\alph*)]
\item $f^{\mathsf T}\Lap uf=E_u(f)/2$ for every $f\in\R^n$. If $\Lap u\preceq\Lap w$, then
$E_u(f)\le E_w(f)$ for all $f$; if $E_u(f)\le E_w(f)$ for all $f$, then $\Lap u\preceq\Lap w$.
\item If $E_u\le E_w$ on $\R^n$, then $\deg_u(k)\le\deg_w(k)$ for every $k$.
\item For $k\in\nset n$ let $w^{(k)}_{xy}=0$ if $k\in\{x,y\}$ or $x=y$, and
$w^{(k)}_{xy}=w_{xy}+w_{xk}w_{ky}/\deg_w(k)$ otherwise. Then $w^{(k)}$ are graph weights and
$E_{w^{(k)}}(f)=E_w(f')$, where $f'$ agrees with $f$ off $k$ and
$f'_k=\sum_yw_{ky}f_y/\deg_w(k)$.
\item Let $\kappa=(k_1,\dots,k_r)$ be a finite sequence of sites, $w^\kappa$ the result of
applying $w\mapsto w^{(k_1)},\dots,w\mapsto w^{(k_r)}$ in turn, and $u|_\kappa$ the graph weights
equal to $u_{xy}$ if $x,y\notin\{k_1,\dots,k_r\}$ and to $0$ otherwise. If $E_u\le E_w$ on $\R^n$,
then $E_{u|_\kappa}(f)\le E_{w^\kappa}(f)$ for every $f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $f^{\mathsf T}\Lap uf=\sum_{i,j}u_{ij}f_i(f_i-f_j)$, and symmetrising in $i,j$ gives $E_u(f)/2$.
(b) $E_v(\mathbf 1_{\{k\}})=2\deg_v(k)$ for graph weights $v$. (c) Only the terms with an endpoint
$k$ change; with $d=\deg_w(k)>0$ and $m=f'_k$ the identity
$\sum_yw_{ky}(f_y-m)^2=(2d)^{-1}\sum_{x,y}w_{kx}w_{ky}(f_x-f_y)^2$ turns them into the added
terms, and for $d=0$ all $w_{ky}$ vanish and $w^{(k)}=w$. (d)
Induction on $r$: $E_{u|_{(k_1)}}(f)\le E_u(f')\le E_w(f')=E_{w^{(k_1)}}(f)$ by (c), since
$E_{u|_{(k_1)}}$ ignores the value at $k_1$, and the pair $u|_{(k_1)},w^{(k_1)}$ again satisfies
the hypothesis.
\end{proof}

Applied to the real and imaginary part of each entry, the same hypothesis gives a matrix form: if
$c,c'\colon\nset n\times\nset n\to\R$ satisfy $E_c\le E_{c'}$ on $\R^n$, then
$\sum_{x,y}c_{xy}\nrm{F_x-F_y}_F^2\le\sum_{x,y}c'_{xy}\nrm{F_x-F_y}_F^2$ for all complex matrices
$F_x$ of a common size.

\begin{proof}[Proof of \cref{thm:biased}]
Call a pair $(c,C)$ \emph{admissible} on $\nset n$ if
$\sum_{x,y}u_{xy}\den s\psi xy\le C\sum_{x,y}w_{xy}\den s\psi xy$ for every $s$ with
$1\le s_i\le c$, all graph weights $u,w$ with $E_u\le E_w$ on $\R^n$ and every
$\psi\colon\Cfg n\to\C$.

\paragraph{The homogeneous comparison}\label{prf:homogeneous}
For $s\equiv1$, $\den 1\psi xy=\ev{I-P_{xy}}\psi$, where $P_{xy}$ exchanges the memberships of $x$
and $y$, and the verified comparison of the transposition forms gives
$\sum_{x,y}u_{xy}\ev{I-P_{xy}}\psi\le146\sum_{x,y}w_{xy}\ev{I-P_{xy}}\psi$ whenever $E_u\le E_w$;
so $(1,146)$ is admissible; \cref{lem:graphforms}(b),(d) and the matrix form above enter its proof.

\paragraph{One step of random elimination}\label{prf:elimination}
We show that if $c\ge1$, $C\ge0$ and $(c,C)$ is admissible, then so is
$(c\sqrt{8/7},2\cdot\frac{64}{49}C)$. Let $1\le s'_k\le c\sqrt{8/7}$ and put
$t_k=\min(s'_k,\sqrt{8/7})$, $s_k=s'_k/t_k$ and $p_k=t_k^{-2}$. Then $1\le s_k\le c$,
$s'=st$, $p_kt_k^2=1$ and $7/8\le p_k\le1$. Retain each site $k$ independently with probability
$p_k$, so that a set $T$ has probability $\pi(T)=\prod_{k\in T}p_k\prod_{k\notin T}(1-p_k)$, and let
$\psi_T(V)=\psi(V)\prod_{k\in V}t_k$ for $V\subseteq T$ and $\psi_T(V)=0$ otherwise. With
$g_{xy}(U)=\abs{s'_x\psi(U\cup\{x\})-s'_y\psi(U\cup\{y\})}^2$, for $x,y\in T$
\[
\den s{\psi_T}xy=\sum_{U\subseteq T\setminus\{x,y\}}\Bigl(\prod_{k\in U}t_k\Bigr)^2g_{xy}(U).
\]
For the demand, note that for $x\ne y$ and $U\not\ni x,y$ the event $U\cup\{x,y\}\subseteq T$ has probability
$p_xp_y\prod_{k\in U}p_k$, and $\prod_{k\in U}t_k^2p_k=1$; hence
$\sum_T\pi(T)\mathbf 1_{x,y\in T}\den s{\psi_T}xy=p_xp_y\den{s'}\psi xy$. As $p_xp_y\ge49/64$ and
the diagonal terms vanish,
$\sum_{x,y}u_{xy}\den{s'}\psi xy\le\frac{64}{49}\sum_T\pi(T)\sum_{x,y}(u|_T)_{xy}\den s{\psi_T}xy$,
where $u|_T$ keeps the pairs inside $T$. For each $T$ let $\kappa_T$ list $\nset n\setminus T$ in
increasing order; by \cref{lem:graphforms}(d) and admissibility at $s$,
$\sum_{x,y}(u|_T)_{xy}\den s{\psi_T}xy\le C\sum_{x,y}w^{\kappa_T}_{xy}\den s{\psi_T}xy$, and
$w^{\kappa_T}_{xy}=0$ unless $x,y\in T$.

For the supply, put for $D,J\subseteq\nset n$
\[
G_{D,J}(x,y)=\sum_{U\not\ni x,y,\ U\cap D=\emptyset}\Bigl(\prod_{k\in U}t_k\Bigr)^2
\prod_{k\in U\cap J}p_k\,g_{xy}(U),\qquad
F_J(x,y)=1+\tfrac12\mathbf 1_J(x)+\tfrac12\mathbf 1_J(y).
\]
Then $G\ge0$ is symmetric, $G_{\emptyset,\nset n}(x,y)=\den{s'}\psi xy$, and
$G_{\nset n\setminus T,\emptyset}(x,y)=\den s{\psi_T}xy$ for $x,y\in T$ by the
identity for $\den s{\psi_T}xy$ above. For $k\notin D$, $G_{D\cup\{k\},J}\le G_{D,J}$, and splitting $U$ by
$k\in U$ gives $G_{D,J\cup\{k\}}=a+p_k(G_{D,J}-a)$ for $k\notin J$, where $a=G_{D\cup\{k\},J}$. In
$a$ no background contains $k$, so inserting $s'_k\psi(U\cup\{k\})$ into the difference gives
$g_{xy}(U)\le2(g_{xk}(U)+g_{ky}(U))$ and hence $a_{xy}\le2(a_{xk}+a_{ky})$ for distinct $x,y,k$.

Let $v$ be graph weights, $k\notin J$, $a,b\ge0$ arrays with $a$ symmetric and
$a_{xy}\le2(a_{xk}+a_{ky})$ for distinct $x,y\ne k$, and $0\le p\le1$ with $1-p\le1/6$; put $Z=\sum_yv_{ky}a_{ky}$. By
symmetry $\sum_{x,y}v_{xy}a_{xy}F_{J\cup\{k\}}=\sum_{x,y}v_{xy}a_{xy}F_J+Z$. Deleting $k$ removes
the terms with an endpoint $k$, worth at least $2Z$ as $F_J\ge1$, and adds
$v_{xk}v_{ky}a_{xy}F_J/\deg_v(k)\le4\,v_{xk}v_{ky}(a_{xk}+a_{ky})/\deg_v(k)$ as $F_J\le2$; summing
over $x,y$ the additions are at most $8Z$, also when $\deg_v(k)=0$. Thus
$\sum v^{(k)}aF_J\le\sum vaF_J+6Z$, and with $F_J\le F_{J\cup\{k\}}$ on $b$,
\[
p\sum_{x,y}v_{xy}(a_{xy}+b_{xy})F_J+(1-p)\sum_{x,y}v^{(k)}_{xy}a_{xy}F_J
\le\sum_{x,y}v_{xy}(a_{xy}+pb_{xy})F_{J\cup\{k\}},
\]
since $6(1-p)Z\le Z$. Now let $\kappa$ be a list of distinct sites with set $J$, $D$ disjoint from
$J$, and for $T\subseteq J$ let $\kappa\setminus T$ be the sublist of sites outside $T$ and
$\pi_J(T)=\prod_{k\in T}p_k\prod_{k\in J\setminus T}(1-p_k)$. By induction on $\kappa$, for all
graph weights $v$,
\[
\sum_{T\subseteq J}\pi_J(T)\sum_{x,y}v^{\kappa\setminus T}_{xy}\,G_{D\cup(J\setminus T),\emptyset}(x,y)
\le\sum_{x,y}v_{xy}\,G_{D,J}(x,y)\,F_J(x,y):
\]
for $\kappa=(k,\kappa')$ with set $J'$ for $\kappa'$, condition on $k$; the induction hypothesis
for $(v^{(k)},D\cup\{k\})$ and for $(v,D)$ bounds the two branches, and the displayed one-site
inequality with $a=G_{D\cup\{k\},J'}$ and $b=G_{D,J'}-a$, so that $a+p_kb=G_{D,J'\cup\{k\}}$, closes the step.
For $\kappa=(0,\dots,n-1)$, $D=\emptyset$ and $v=w$ we have $F\equiv2$, and the left side is
$\sum_T\pi(T)\sum_{x,y}w^{\kappa_T}_{xy}\den s{\psi_T}xy$. Therefore
$\sum_{x,y}u_{xy}\den{s'}\psi xy\le\frac{64}{49}\cdot C\cdot2\sum_{x,y}w_{xy}\den{s'}\psi xy$.

\paragraph{Conclusion}\label{prf:biased}
By induction on $m$ with the step above at $c=(\sqrt{8/7})^m\ge1$, the pair
$((\sqrt{8/7})^m,146(128/49)^m)$ is admissible. Let $s,u,w$ be as in \cref{thm:biased}. Then
$E_u\le E_w$ by \cref{lem:graphforms}(a). For $i\ne j$, $\ev{\Dloc sij}\psi=\den s\psi ij$, so by
symmetry and $\den s\psi ii=0$, $\ev{\Dop su}\psi=\frac12\sum_{x,y}u_{xy}\den s\psi xy$, and the same
holds for $w$. Hence $\ev{\Dop su}\psi\le146(128/49)^m\ev{\Dop sw}\psi$ for every $\psi$; both
operators are Hermitian, so the difference is positive semidefinite.
\end{proof}

In bit-string coordinates the same scheme gives the following bounds for arbitrary positive
fields of bounded ratio. Faggionato and Martinelli state a moving-particle estimate for coordinate
paths in lattice boxes, linear in the path length, crediting Quastel for the disordered case
\cite[Lemma~A.7]{FM}. Quastel proves an estimate on the line with external field in $[-B,B]$ and
factor $e^{13B}L$ \cite[Lemma~5.2]{Quastel}. Clause (b) below applies to arbitrary walks.

\begin{lemma}\label{lem:energy}
Let $K\ge1$, $a>0$, $n\in\N$, $s\colon\nset n\to\R$ with $a\le s_i\le aK$ for all $i$, and
$\psi\colon\Bits n\to\C$; write $d_{ij}=\den s\psi ij$.
\begin{enumerate}[label=(\alph*)]
\item For all graph weights $u,w$ with $\Lap w-\Lap u\succeq0$,
\[
\sum_{i<j}u_{ij}d_{ij}\le146\cdot2^{\clp{16K^2\ln K}}K^4\sum_{i<j}w_{ij}d_{ij}.
\]
\item For every $v\colon\N\to\nset n$ and all $t,m\in\N$ with $t\le2^m$,
$d_{v(0)v(t)}\le(2K^2)^m\sum_{i<t}d_{v(i)v(i+1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $s_i\psi=(s_i/a)(a\psi)$, $d$ is unchanged when $(s,\psi)$ is replaced by $(s/a,a\psi)$, so
we may assume $1\le s_i\le K$.

\paragraph{Three sites and walks}\label{prf:walks}
For distinct $i,j,k$ we show $d_{ij}\le2K^2(d_{ik}+d_{kj})$. Fix $x$ with $x_i=1$, $x_j=0$. If
$x_k=0$, insert $s_k\psi(x^{(ik)})$ into $s_i\psi(x)-s_j\psi(x^{(ij)})$ and square,
using $K\ge1$. If $x_k=1$,
write $z_{uv}$ for the amplitude of the configuration with ones at $u,v$ among $i,j,k$; then
\[
s_iz_{ik}-s_jz_{jk}=\tfrac{s_i}{s_k}(s_kz_{ik}-s_jz_{ij})+\tfrac{s_j}{s_k}(s_iz_{ij}-s_kz_{jk}),
\]
both ratios are at most $K$, and $\abs{r\alpha+r'\beta}^2\le2K^2(\abs\alpha^2+\abs\beta^2)$. Summing
over $x$, the four kinds of terms obtained, reindexed by $x\mapsto x^{(ik)}$ and $x\mapsto x^{(kj)}$,
add up to $d_{ik}+d_{kj}$. Clause (b) follows by induction on $m$: for $m=0$, $t\le1$; for the step
split $t=\fl{t/2}+(t-\fl{t/2})$, both parts at most $2^m$, apply the three-site bound at $v(0)$,
$v(\fl{t/2})$, $v(t)$ when they are distinct and $\den s\psi ii=0$ with $2K^2\ge1$ otherwise, and
then the induction hypothesis to the two subwalks.

\paragraph{Interpolation of the field}\label{prf:interpolation}
Say that $s$ has factor $C$ if $\sum_{i,j}u_{ij}\den s\phi ij\le C\sum_{i,j}w_{ij}\den s\phi ij$
for all graph weights $u,w$ with $E_u\le E_w$ and all $\phi$. By \cref{lem:graphforms}(a) and since
ordered sums are twice the sums over $i<j$, clause (a) follows once $s$ has factor
$146\cdot2^NK^4$, $N=\clp{16K^2\ln K}$. The field $s\equiv1$ has factor $146$ by the qubit case of
\cite[Theorem~1.1]{LiIP}, verified in \texttt{B0118}.
Step: if $s$ has factor $C\ge0$, $1\le s_it_i\le K$, $p_it_i^2=1$ and $0<r\le p_i\le1$ with
$1-p_i\le1/(8K^2)$, then $st$ has factor $2C/r^2$. Retain sites as in \pref{prf:elimination}, with
retained set $T$, restricted state $\phi_T$ and $w^T=w^{\kappa_T}$. The demand identity there with
$p_ip_j\ge r^2$, the factor of $s$ and \cref{lem:graphforms}(d) bound the demand by
$r^{-2}C\,\mathbb E\sum_{i,j}w^T_{ij}\den s{\phi_T}ij$. In the supply a background $U$ with
$U\cap\{i,j\}=\emptyset$ has, after cancelling $\prod_{k\in U}p_kt_k^2=1$, the coefficient
$p_ip_j\,\mathbb E\,w^{T\cup U\cup\{i,j\}}_{ij}\le p_ip_j\,\mathbb E\,w^{T\cup\{i,j\}}_{ij}=\mathbb E\,w^T_{ij}$,
by monotonicity of reduced weights at two retained endpoints. So the supply is at most
$\mathbb E\sum_{i,j}w^T_{ij}\den{st}\phi ij$, and the Bernoulli elimination estimate of \texttt{B0167}
for symmetric $d\ge0$ with $d_{ij}\le\Gamma(d_{ik}+d_{kj})$, $\Gamma=2K^2\ge1$ (\pref{prf:walks}), and
$1-p_i\le1/(4\Gamma)$ bounds this by $2\sum_{i,j}w_{ij}\den{st}\phi ij$.
If $K=1$ then $N=0$. If $K>1$, apply the step $N$ times to $s^{j/N}$ with $t=s^{1/N}$,
$p_i=s_i^{-2/N}$, $r=K^{-2/N}$: $1-p_i\le2\ln K/N\le1/(8K^2)$ and $146(2/r^2)^N=146\cdot2^NK^4$. With
$N'=\clp{64K^6\ln K}$ and $r=1-1/(32K^6)$, $2/r^2\le9/4$, so every $1\le s_i\le K$ has factor
$146(9/4)^{N'}\le\Gc K$ (\eqref{eq:cutconstants}), also for $K=1$, as used in \cref{lem:layercount}.
\end{proof}

\paragraph{Scaling and two-sided bounds}
Let $u,w$ be graph weights on $\nset n$. If $K\ge1$, $a>0$, $a\le s_i\le aK$ for all $i$ and
$\Lap u\preceq\Lap w$, then $\Dop su\preceq146(128/49)^{N_K}\Dop sw$ with
$N_K=\clp{2\ln K/\ln(8/7)}$, and $\Dop su\preceq146\cdot\frac{128}{49}K^{15}\Dop sw$. If $m\in\N$,
$1\le s_i\le(\sqrt{8/7})^m$ for all $i$, $0\le\delta<1$ and
$(1-\delta)\Lap w\preceq\Lap u\preceq(1+\delta)\Lap w$, then
$(1-\delta)\Dop sw\preceq146(128/49)^m\Dop su$ and $\Dop su\preceq146(128/49)^m(1+\delta)\Dop sw$.
All four bounds follow from \cref{thm:biased}: the first two for the field $s/a$ with values in
$[1,(\sqrt{8/7})^{N_K}]$, since $\ev{\Dop{as}u}\psi=a^2\ev{\Dop su}\psi$, $(128/49)^2\le(8/7)^{15}$ and
$\Dop sw\succeq0$; the last two for the pairs $((1-\delta)w,u)$ and $(u,(1+\delta)w)$.

\paragraph{Walks of linear length}
Let $v\colon\N\to\nset n$ and $t\in\N$. If $m\in\N$, $1\le s_i\le(\sqrt{8/7})^m$ for all $i$ and
$\psi\colon\Cfg n\to\C$, then
$\den s\psi{v(0)}{v(t)}\le146(128/49)^mt\sum_{i<t}\den s\psi{v(i)}{v(i+1)}$; if $K\ge1$, $a>0$ and
$a\le s_i\le aK$ for all $i$, the same holds with $N_K$ in place of $m$. Under the hypotheses of
\cref{lem:energy} and with its $d_{ij}$, if $t\ge1$, then
$d_{v(0)v(t)}\le146\cdot2^{\clp{16K^2\ln K}}K^4t\sum_{i<t}d_{v(i)v(i+1)}$. All three follow from the
comparisons with $u$ the pair $\{v(0),v(t)\}$ and $w$ the sum of the steps $\{v(i),v(i+1)\}$, scaled
so that $\Lap u\preceq\Lap w$ by $(f_{v(0)}-f_{v(t)})^2\le t\sum_{i<t}(f_{v(i)}-f_{v(i+1)})^2$.

For positive $s$ and $F\colon\Cfg n\to\C$ let
$\mu_s(U)=\prod_{i\in U}s_i^{-2}/\prod_{i\in\nset n}(1+s_i^{-2})$ and
$\eta^s_{ij}(F)=\sum_{U\subseteq\nset n\setminus\{i,j\}}\mu_s(U)\abs{F(U\cup\{i\})-F(U\cup\{j\})}^2$.

\begin{corollary}\label{cor:field}
Let $s_k>0$ for all $k$. Then $\mu_s(U)>0$ for all $U$, $\sum_U\mu_s(U)=1$, and
$\den s{\psi_F}ij=\eta^s_{ij}(F)$ for all $F$ and $i,j$, where $\psi_F(U)=\sqrt{\mu_s(U)}F(U)$. Let $u,w$
be graph weights on $\nset n$ with $\Lap u\preceq\Lap w$. If $m\in\N$ and $1\le s_i\le(\sqrt{8/7})^m$
for all $i$, then $\sum_{i<j}u_{ij}\eta^s_{ij}(F)\le146(128/49)^m\sum_{i<j}w_{ij}\eta^s_{ij}(F)$ for
every $F$; if $K\ge1$, $a>0$ and $a\le s_i\le aK$ for all $i$, the same holds with the factor
$146(128/49)^{N_K}$.
\end{corollary}

\begin{proof}
For $i\notin U$, $s_i\sqrt{\mu_s(U\cup\{i\})}=\sqrt{\mu_s(U)}$, and expanding $\prod_i(1+s_i^{-2})$
gives the normalisation. The comparisons are \cref{thm:biased} and the scaled bound above evaluated
at $\psi_F$, since $\ev{\Dop su}{\psi}=\sum_{i<j}u_{ij}\den s\psi ij$.
\end{proof}

\section{Expanding blocks and spectral counting}\label{sec:spectrum}


For finite $F\subseteq\nset n\times\nset n$ and $S\subseteq\nset n$ let
$\operatorname{vol}_F(S)=\sum_{(i,j)\in F}(\mathbf 1_S(i)+\mathbf 1_S(j))$,
$\deg_F(x)=\operatorname{vol}_F(\{x\})$, and let $\partial_F(S)$ count the pairs of $F$ with exactly one
entry in $S$. For $\Lambda>0$, $F$ is \emph{$\Lambda$-expanding on $W\subseteq\nset n$} if all entries of
pairs of $F$ lie in $W$, $\deg_F(x)\ge\card F/(\Lambda\card W)$ for $x\in W$, and
$\operatorname{vol}_F(S)\le\Lambda\partial_F(S)$ for every $S\subseteq W$ with
$\operatorname{vol}_F(S)\le\card F$. We use $E_u$ as in \cref{sec:bias}. A matrix $w\in\R^{\nset n\times\nset n}$ has \emph{gap
$\gamma$ on $V\subseteq\nset n$} if
$\gamma\sum_{x\in V}(g_x-\card V^{-1}\sum_{y\in V}g_y)^2\le\sum_{w_{ij}\ne0}(g_i-g_j)^2$ for all
$g\colon\nset n\to\R$, and \emph{graph gap $\gamma$} if this holds for $V=\nset n$.

\begin{lemma}\label{lem:blocks}
Let $n\ge2$, $U\subseteq\nset n$ and $F\subseteq\nset n\times\nset n$ loopless with all entries in $U$.
There is a finite set $\mathcal B$ of pairs $(W,E)$, with $W\subseteq U$ and $E\subseteq F$ nonempty,
loopless and $16\ell$-expanding on $W$, such that distinct members have disjoint $E$, the sets $E$
have union $F$, and $\sum_{(W,E)\in\mathcal B}\card W\le\nlog{(2\card F)}\card U$.
\end{lemma}

\begin{proof}
Let $\Lambda=16\ell$ and $\varphi=1/\Lambda$; for loopless $F$ with entries in $W$,
$\operatorname{vol}_F(W)=2\card F$, so the expansion condition reads $\varphi\operatorname{vol}_F(S)\le\partial_F(S)$
whenever $2\operatorname{vol}_F(S)\le\operatorname{vol}_F(W)$. Put $\tau(0)=0$, $\tau(k)=(1+\ln k)/\Lambda$ for
$k\ge1$, and $\Pi_k(e)=\tau(k)+2\varphi\ln(2e)/\ln2$ for $e\ge1$. Then $\tau$ is nondecreasing and
$\tau(k)\ge\tau(k-1)+1/(\Lambda k)$ for $k\ge1$, as $\ln(k/(k-1))\ge1/k$ for $k\ge2$.

\emph{One round.} We show by induction on $k=\card U$: there are pairs $(W,E)$ as in the lemma with
pairwise disjoint $W$, and the set $D$ of pairs of $F$ in none of their $E$ satisfies
$\card D\le e\,\Pi_k(e)$, $e=\card F$, if $F\ne\emptyset$. If $F=\emptyset$ there are no pairs and
$D=\emptyset$. Otherwise let $U'\subseteq U$ be the set of entries of pairs of $F$.
(i) If some $x\in U'$ has $\deg_F(x)<e/(\Lambda\card{U'})$, put the pairs at $x$ into $D$ and apply the
induction hypothesis to $U'\setminus\{x\}$ and the other pairs, at most $e$ of them. Since $\tau$ and
$e\mapsto e\ln(2e)$ are nondecreasing, the deferred $\deg_F(x)$ pairs are paid by
$\tau(\card{U'})-\tau(\card{U'}-1)\ge1/(\Lambda\card{U'})$.
(ii) Otherwise, if some $S\subseteq U'$ has $2\operatorname{vol}_F(S)\le2e$ and
$\partial_F(S)<\varphi\operatorname{vol}_F(S)$, put the $c=\partial_F(S)$ pairs across $S$ into $D$ and
apply the induction hypothesis to $S$ and to $T=U'\setminus S$, both nonempty and smaller than
$U'$, with their $a$ and $b$ inner pairs; children without pairs contribute nothing. Then
$e=a+b+c$ and $2a+c\le e$, so $4a\le2e$ and $a\ln(2a)\le a\ln(2e)-a\ln2$: the logarithmic term
saves $2\varphi a$ on $S$. As $c<\varphi(2a+c)$ and $2\varphi\le\Pi_k(e)$, the cost $c$ is at most
$2\varphi a+c\,\Pi_k(e)$, and the total is at most $(a+b+c)\Pi_k(e)$.
(iii) Otherwise $(U',F)$ is one pair of the required kind and $D=\emptyset$: $F$ is nonempty and
loopless with entries in $U'$, and the failure of (i) and (ii) is the degree and the expansion
condition.

\emph{Repetition.} For $k\le n$ and $1\le e\le n^2$, $\tau(k)\le(1+\ln n)/\Lambda\le1/(16\ln2)$ and
$2\varphi\ln(2e)/\ln2\le4\varphi\ell/\ln2=1/(4\ln2)$, so $\Pi_k(e)\le5/(16\ln2)<1/2$ and
$2\card D\le\card F$. The lemma follows by induction on $\card F$: for $F=\emptyset$ take
$\mathcal B=\emptyset$; otherwise take the pairs of one round on $(U,F)$, whose sets $W$ are disjoint
subsets of $U$, together with the family the induction hypothesis gives for $(U,D)$. The sum of the
$\card W$ is at most $(1+\nlog(2\card D))\card U\le\nlog(2\card F)\card U$ if $D\ne\emptyset$, since
$4\card D\le2\card F$, and at most $\card U\le\nlog(2\card F)\card U$ if $D=\emptyset$.
\end{proof}

\begin{lemma}\label{lem:gap}
Let $V\subseteq\nset n$, $E\subseteq\nset n\times\nset n$ loopless with entries in $V$, and
$\varphi,\delta\ge0$ with $\varphi\operatorname{vol}_E(S)\le\partial_E(S)$ for $S\subseteq V$ with
$2\operatorname{vol}_E(S)\le\operatorname{vol}_E(V)$ and $\delta\le\deg_E$ on $V$. Then
$\frac{\varphi^2}2\delta\sum_{x\in V}(g_x-\card V^{-1}\sum_{y\in V}g_y)^2\le\sum_{(i,j)\in E}(g_i-g_j)^2$
for all $g\colon\nset n\to\R$.
\end{lemma}

\begin{proof}
Choose $c$ such that $\{x\in V:g_x>c\}$ and $\{x\in V:g_x<c\}$ have volume at most
$\operatorname{vol}_E(V)/2$. For $h=(g-c)^+$ and $h=(c-g)^+$ the hypothesis, summed over the level
sets of $h^2$, gives $\varphi\sum_{x\in V}\deg_E(x)h_x^2\le\sum_{(i,j)\in E}\abs{h_i^2-h_j^2}$, and
Cauchy--Schwarz turns this into
$\frac{\varphi^2}2\sum_{x\in V}\deg_E(x)h_x^2\le\sum_{(i,j)\in E}(h_i-h_j)^2$. The two parts add up to
at most $\sum_E(g_i-g_j)^2$; the degree bound and the fact that the mean minimises
$\sum_{x\in V}(g_x-c)^2$ conclude.
\end{proof}

In the bit-string form let $\Dloc1ij$ denote the local term of ${\xv1ij}{\xv1ij}^*$ at $(i,j)$ on
$\C^{\Bits n}$.

\begin{lemma}\label{lem:layercount}
Let $L\subseteq\nset n$ with $L$ and $L^c=\nset n\setminus L$ nonempty, and
$J_L=\card L^{-1}\sum_{i<j\text{ in }L}\Dloc1ij+\card{L^c}^{-1}\sum_{i<j\text{ in }L^c}\Dloc1ij$.
\begin{enumerate}[label=(\alph*)]
\item For $x\ge0$, at most $(\card L+1)^{\flp{2x}+1}(\card{L^c}+1)^{\flp{2x}+1}$ eigenvalues of $J_L$,
with multiplicity, are at most $x$.
\item Let $K\ge1$, $\alpha,\beta\in[1,K]$, $s=\side L\alpha\beta$, $w\ge0$ with $i\in L$, $j\notin L$
whenever $w_{ij}\ne0$, $\theta>0$ with $w_{ij}\in\{0\}\cup[\theta,\infty)$, and let $w$ have graph gap
$\gamma>0$. Then, with $\Gc K$ of \eqref{eq:cutconstants}, $\frac{\gamma\theta}{\Gc K}\re\ev{J_L}\psi\le\Qen sw\psi$ for all $\psi$.
\item Let $K\ge1$, $s\colon\nset n\to[1,K]$, $w\ge0$ with zero diagonal, $\theta>0$ with
$w_{ij}\in\{0\}\cup[\theta,\infty)$, let $w$ have graph gap $\gamma>0$, and $i\ne j$. Then
$\den s\psi ij\le\frac{2\Gc K}{\gamma\theta}\Qen sw\psi$ for all $\psi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $a=\card L$, $b=\card{L^c}$, and for $A\in\{L,L^c\}$ let $S_A=\sum_{i<j\text{ in }A}\Dloc1ij$,
let $D_A$ map $\varphi$ to $y\mapsto\sum\varphi(y')$ over the $y'$ obtained from $y$ by turning one
$0$ in $A$ into $1$, and $R_A$ likewise turning one $1$ into $0$. If $y$ has $r$ ones in $A$,
\[
(R_AD_A+S_A)\varphi(y)=r(\card A-r+1)\varphi(y),\qquad(D_AR_A+S_A)\varphi(y)=(r+1)(\card A-r)\varphi(y).
\]
Let $\mathcal W$ be spanned by the eigenvectors of $J_L$ with eigenvalue at most $x$, and $P_{pq}$
project onto the strings with $p$ ones in $L$ and $q$ in $L^c$. These maps commute with exchanges
of two sites on one side, hence with $J_L$, so they preserve $\mathcal W$, and
$\dim\mathcal W\le\sum_{p\le a,q\le b}\dim P_{pq}\mathcal W$. On $\mathcal W$,
$\ev{S_L}\varphi\le ax\nrm\varphi^2$, as $S_{L^c}\succeq0$. If $\varphi\in P_{p+1,q}\mathcal W$, $D_L\varphi=0$,
$2(p+1)\le a$ and $2x<p+1$, then $S_L\varphi=(p+1)(a-p)\varphi$ and $ax\le2x(a-p)<(p+1)(a-p)$, so
$\varphi=0$ and $D_L$ embeds $P_{p+1,q}\mathcal W$ into $P_{pq}\mathcal W$; if $a\le2p$ and $2x<a-p$,
$R_L$ embeds $P_{pq}\mathcal W$ into $P_{p+1,q}\mathcal W$ by the second identity. Iterating on both
sides, $\dim P_{pq}\mathcal W\le\dim P_{p'q'}\mathcal W\le\binom a{p'}\binom b{q'}$ with
$\min(p',a-p'),\min(q',b-q')\le\flp{2x}$, which is at most $(a+1)^{\flp{2x}}(b+1)^{\flp{2x}}$; sum over
the $(a+1)(b+1)$ pairs $(p,q)$.

(b) Let $u$ be $\gamma\theta/a$ on distinct pairs inside $L$, $\gamma\theta/b$ inside $L^c$, $0$
elsewhere, and $\tilde w_{ij}=w_{ij}+w_{ji}$, graph weights as the cut forces $w_{ii}=0$. With $\bar g$, $\bar g_A$ the means over $\nset n$ and $A$,
$\frac1{2\card A}\sum_{i,j\in A}(g_i-g_j)^2=\sum_A(g-\bar g_A)^2\le\sum_A(g-\bar g)^2$ and
$\gamma\sum(g-\bar g)^2\le\sum_{w_{ij}\ne0}(g_i-g_j)^2\le\theta^{-1}\sum w_{ij}(g_i-g_j)^2$, so
$E_u\le E_{\tilde w}$. The field comparison of \pref{prf:interpolation} with constant
$\Gc K$ gives $\sum u_{ij}\den s\psi ij\le\Gc K\sum\tilde w_{ij}\den s\psi ij=2\Gc K\Qen sw\psi$. On
a side the field is a constant $r\ge1$, and $\ev{\Dloc1ij}\psi=\den1\psi ij=\den1\psi ji$, so
$\sum_{i\ne j\in A}\den s\psi ij\ge2\re\ev{S_A}\psi$; hence
$2\gamma\theta\re\ev{J_L}\psi\le2\Gc K\Qen sw\psi$.
(c) As $(g_i-g_j)^2\le2\sum(g-\bar g)^2$, the same chain bounds the energy of the weights $1$ at
$(i,j),(j,i)$ by that of $\frac2{\gamma\theta}\tilde w$, and the field comparison gives
$2\den s\psi ij\le\frac{4\Gc K}{\gamma\theta}\Qen sw\psi$.
\end{proof}

\section{Simultaneous approximation}\label{sec:sign}


This section proves the block estimate on which the explicit constants of \cref{thm:cuts} rest
(\pref{prf:cutcost}). One round keeps at most half of the support with doubled weights; the
signs are chosen so that the error is small relative to the current Hamiltonian of every field
at once. Above the bottom spectral band the inverse of the Hamiltonian is bounded by the
reciprocal of the lower band edge; in the bottom band it is not, and there each term is compared with the original Hamiltonian
instead, which the current one dominates up to a factor two along the iteration.

In this section $\Dloc sij$ denotes $\Mloc{({\xv sij}{\xv sij}^*)}ij$ in the bit-string form,
for $s\in\R^{\nset v}$ and $i\ne j$, and $\mathcal B_s(x)=\sum_{i\ne j}x_{ij}\Dloc sij$ for
$x\in\R^{\nset v\times\nset v}$, so that $\ev{\mathcal B_s(x)}\psi=\Qen sx\psi$. For a Hermitian
$X$ and $r\in\R$, $\#_r(X)$ is the number of eigenvalues of $X$ at most $r$, with multiplicity.

\begin{proposition}\label{prop:round}
Let $v,m\in\N$, $K,\omega,\rho,r_0,\eta\in\R$ with $\omega,\rho\ge0$, $r_0,\eta>0$, $\Lambda\ge1$
in $\N$ and $q\colon\N\to\N$. Let $s_\nu\in\R^{\nset v}$ with $s_\nu(i)^2\le K^2$ for
$\nu\in\nset m$, $i\in\nset v$, and let $x\in\R^{\nset v\times\nset v}$ with $0\le x_{ij}\le\omega$
for all $i,j$. Let $H_{0,\nu}\succeq0$ on $\C^{\Bits v}$ and $H_\nu=\mathcal B_{s_\nu}(x)$, and
suppose that for all $\nu$: $H_\nu-\frac12H_{0,\nu}\succeq0$; $\rho H_{0,\nu}-\Dloc{s_\nu}ij\succeq0$
whenever $i\ne j$ and $x_{ij}\ne0$; every eigenvalue of $H_\nu$ is less than $2^\Lambda r_0$. Put
$\kappa_0=2\omega\rho$ and $\kappa_j=2\omega K^2/(2^jr_0)$ for $j\ge1$. If
\[
\sum_{\nu\in\nset m}\sum_{j<\Lambda}
\frac{(2q_j+1)^{q_j+1}(9\kappa_j)^{q_j+1}\,\#_{2^{j+2}r_0}(H_{0,\nu})}{\eta^{2q_j+2}}<1,
\]
then there is $x'\in\R^{\nset v\times\nset v}$ with $x'_{ij}\ge0$ for all $i,j$, $x'_{ij}=0$
whenever $x_{ij}=0$, $x'_{ij}\le2x_{ij}$ for all $i,j$, $2\scount{x'}\le\scount x$, and, for every
$\nu$ and with $\delta=(2\sqrt\Lambda+1)\eta$,
$(1-\delta)H_\nu\preceq\mathcal B_{s_\nu}(x')\preceq(1+\delta)H_\nu$.
\end{proposition}

\begin{proof}
For each $\nu$ write $H=H_\nu$, $s=s_\nu$; what is built from them below depends on $\nu$. Let $F$ be the set of $e=(i,j)$ with $i\ne j$ and
$x_e\ne0$, so $\card F=\scount x$ and $H=\sum_{e\in F}X_e$ with $X_e=x_e\Dloc sij\succeq0$. Let
$R$ be $t\mapsto t^{-1/2}$ applied to $H$ with $0^{-1/2}=0$, and $A_e=RX_eR$; then
$\sum_eA_e=RHR$ is the projection $U_0$ onto the range of $H$. An eigenvalue $t>0$ lies in band
$b(t)=\nlog{\flp{t/r_0}}$, so band $0$ is $(0,2r_0)$, band $j\ge1$ is $[2^jr_0,2^{j+1}r_0)$, and
$b(t)<\Lambda$ by hypothesis. Let $P_j$ and $U_j$ be the spectral projections of $H$ onto the
positive eigenvalues of band $j$ and of bands at least $j$, and
$Y_{e,j}=P_jA_eU_j+U_jA_eP_j-P_jA_eP_j$. For $\sigma\in\{\pm1\}^F$ put
$Z_{\sigma,j}=\sum_e\sigma_eY_{e,j}$.

\paragraph{Even moments}\label{prf:moments}
For Hermitian $Y_e$, $e\in F$, $V=\sum_eY_e^2$ and $Z_\sigma=\sum_e\sigma_eY_e$,
\[
\textstyle\sum_\sigma\tr Z_\sigma^{2q+2}\le(2q+1)^{q+1}2^{\card F}\tr V^{q+1}\qquad(q\in\N)
\]
(for comparison, for $p=1$ and $p\ge3/2$ the matrix Khintchine inequality bounds
$(\mathbb E\nrm{\sum_k\varepsilon_kA_k}_{2p}^{2p})^{1/(2p)}$ for Rademacher signs by
$\sqrt{2p-1}\,\nrm{(\sum_kA_k^2)^{1/2}}_{2p}$ in Schatten norms \cite[Corollary~7.3]{Mackey}). Write
$\tr Z_\sigma^{2q+2}=\sum_e\sigma_e\tr(Y_eZ_\sigma^{2q+1})$ and pair $\sigma$ with its flip at $e$,
giving $Z_\pm=Z'\pm Y_e$. Telescoping,
$\tr Y_eZ_+^{2q+1}-\tr Y_eZ_-^{2q+1}=2\sum_{r=0}^{2q}\tr(Y_eZ_+^rY_eZ_-^{2q-r})$; in eigenbases of
$Z_\pm$ the $r$-th trace is $\sum_{k,l}a_k^rb_l^{2q-r}\abs{\ip{u_k}{Y_ev_l}}^2$, and
$a^rb^{2q-r}+a^{2q-r}b^r\le a^{2q}+b^{2q}$ gives $E\le(2q+1)\sum_\sigma\tr(VZ_\sigma^{2q})$ for the
left side $E$. In eigenbases of $V\succeq0$ and $Z_\sigma$ the scalar Young inequality
$cz^{2q}\le\frac{(2q+1)^q}{q+1}c^{q+1}+\frac q{(q+1)(2q+1)}z^{2q+2}$ ($c\ge0$) bounds the last sum,
and solving for $E$ gives the claim.

\paragraph{One band}\label{prf:oneband}
Let $P,U$ be Hermitian with $P^2=P$, $U^2=U$, $PU=UP=P$, $I-P,I-U\succeq0$, let $A_e\succeq0$
with $\sum_ePA_eP=P$, $\sum_eUA_eU=U$, $\kappa\ge0$ with $UA_eU\preceq\kappa I$ for all $e$, and
$Y_e=PA_eU+UA_eP-PA_eP$ Hermitian. Then for $\eta>0$ the number of $\sigma$ with
$\tr Z_\sigma^{2q+2}\ge\eta^{2q+2}$ is at most
$2^{\card F}(2q+1)^{q+1}(9\kappa)^{q+1}\tr P/\eta^{2q+2}$. Indeed, since $UA_eU\preceq\kappa I$, the operator
$A_e^{1/2}U$ has norm at most $\sqrt\kappa$. Consequently $A_e^{1/2}UA_e^{1/2}\preceq\kappa I$, and
conjugation by $A_e^{1/2}$ gives $A_eUA_e\preceq\kappa A_e$. Conjugating $UA_eU\preceq\kappa I$ by $P$
gives $PA_eP\preceq\kappa P\preceq\kappa I$, and the same argument with $P$ in place of $U$ gives
$A_ePA_e\preceq\kappa A_e$. With $Z_e=PA_eU$ and $W_e=PA_eP$, $Y_e=Z_e+Z_e^*-W_e$ and
$Y_e^2\preceq3(Z_e^*Z_e+Z_eZ_e^*+W_e^2)$. The three sums are $\sum_eU(A_ePA_e)U\preceq\kappa U$,
$\sum_eP(A_eUA_e)P\preceq\kappa P$ and $\sum_eP(A_ePA_e)P\preceq\kappa P$, and the first two have
equal traces. So $V=\sum_eY_e^2\preceq9\kappa I$ and $\tr V\le9\kappa\tr P$, whence
$\tr V^{q+1}\le(9\kappa)^q\tr V\le(9\kappa)^{q+1}\tr P$. Even powers have nonnegative trace, so
the count times $\eta^{2q+2}$ is at most $\sum_\sigma\tr Z_\sigma^{2q+2}$, and \pref{prf:moments}
concludes.

\paragraph{Leverage and band dimension}
For $j=0$, $(2\omega\rho)(H-\frac12H_0)+\omega(\rho H_0-\Dloc sij)+(\omega-x_e)\Dloc sij\succeq0$
gives $X_e\preceq\kappa_0H$, so $U_0A_eU_0=A_e\preceq\kappa_0I$. For $j\ge1$,
$\Dloc sij\preceq(s_i^2+s_j^2)I$ gives $X_e\preceq2\omega K^2I$, and $U_jR^2U_j\preceq(2^jr_0)^{-1}I$
gives $U_jA_eU_j\preceq\kappa_jI$. Moreover $\tr P_j\le\#_{2^{j+1}r_0}(H)\le\#_{2^{j+2}r_0}(H_0)$,
the second step by the min--max principle since $H\succeq\frac12H_0$.

\paragraph{Common signs}
Let $\mathcal S_{\nu,j}$ be the set of $\sigma$ with
$\tr Z_{\sigma,j}^{2q_j+2}\ge\eta^{2q_j+2}$ for the field $\nu$. By \pref{prf:oneband} with
$P=P_j$, $U=U_j$, $\kappa=\kappa_j$ (the sums hold because $\sum_eA_e=U_0$), the hypothesis gives
$\sum_{\nu,j}\card{\mathcal S_{\nu,j}}<2^{\card F}$. Each $\mathcal S_{\nu,j}$ is invariant under
$\sigma\mapsto-\sigma$, so some $\sigma$ lies in no $\mathcal S_{\nu,j}$ and has at most
$\card F/2$ entries $+1$. For it every eigenvalue of every $Z_{\sigma,j}$ has absolute value less
than $\eta$.

\paragraph{Telescoping and conjugation}
Let $\Delta=\sum_e\sigma_eA_e=U_0\Delta U_0$. Since $U_j=P_j+U_{j+1}$ and $U_\Lambda=0$,
$\Delta=\sum_{j<\Lambda}(U_j\Delta U_j-U_{j+1}\Delta U_{j+1})=\sum_{j<\Lambda}Z_{\sigma,j}$. For
$z$ and $Y=Z_{\sigma,j}$ one has $P_jYU_j=P_j\Delta U_j$ and $P_jYP_j=P_j\Delta P_j$, so
$\ip z{Yz}=2\re\ip{P_jz}{YU_jz}-\ip{P_jz}{YP_jz}$ and, for $t>0$,
$\abs{\ip z{Yz}}\le(t+\eta)\nrm{P_jz}^2+t^{-1}\eta^2\nrm z^2$. Summing over $j$ with
$\sum_j\nrm{P_jz}^2\le\nrm z^2$ and $t=\sqrt\Lambda\eta$ gives
$-\delta I\preceq\Delta\preceq\delta I$. As $X_e\preceq H$, $H^{1/2}A_eH^{1/2}=X_e$, and
conjugating by $H^{1/2}$ gives $-\delta H\preceq\sum_e\sigma_eX_e\preceq\delta H$.

\paragraph{The new weights}
Let $x'_e=2x_e$ if $e\in F$ and $\sigma_e=1$, and $x'_{ij}=0$ otherwise. Then
$\mathcal B_{s_\nu}(x')=H_\nu+\sum_e\sigma_eX_e$ for every $\nu$, $0\le x'\le2x$, $x'$ vanishes
where $x$ does, and $\scount{x'}\le\card{\{e:\sigma_e=1\}}\le\scount x/2$.
\end{proof}

Iterating \cref{prop:round} with the original Hamiltonians as references gives the block
estimate; each round at least halves the count of edges, and the error of a round
with $k$ edges is of order $k^{-1/2}$, so the errors sum to a multiple of the final one. The
following scalar function records the accumulated error.

\begin{lemma}\label{lem:deviation}
Let $c\ge0$ and $N\in\N$ with $N\ge1$, and for $k\in\N$ let $b(k)=0$ if $k\le N$ and
$b(k)=4c(2/\sqrt N-1/\sqrt k)$ if $k>N$. Then $b(k)\ge0$ for every $k\in\N$, and
$c/\sqrt k+b(k_1)\le b(k)$ for all $k,k_1\in\N$ with $N<k$ and $8k_1\le5k$.
\end{lemma}

\begin{proof}
For $k>N$, $1/\sqrt k\le1/\sqrt N$ gives $b(k)\ge0$. Let $N<k$ and $8k_1\le5k$. If $k_1\le N$, the
claim reads $5c/\sqrt k\le8c/\sqrt N$, which holds as $k>N$ and $c\ge0$. Otherwise
$25k_1\le16k$, so $5/\sqrt k\le4/\sqrt{k_1}$, and the claim reads $5c/\sqrt k\le4c/\sqrt{k_1}$.
\end{proof}

\begin{proposition}\label{prop:signedblock}
Let $K\ge1$, $v,m\in\N$, $\alpha,\beta\colon\nset m\to\R$ with $1\le\alpha_\nu,\beta_\nu\le K$,
$L\subseteq\nset v$, and $w\in\R^{\nset v\times\nset v}$ with $w_{ij}\ge0$ for all $i,j$ and
$i\in L$, $j\notin L$ whenever $w_{ij}\ne0$. Let $\theta>0$ with $w_{ij}=0$ or
$\theta\le w_{ij}\le2\theta$ for all $i,j$, and $\gamma>0$ with
$\gamma\sum_i(g_i-\sum_kg_k/v)^2\le\sum_{i,j:\,w_{ij}\ne0}(g_i-g_j)^2$ for all $g\in\R^{\nset v}$.
Let $\Lambda\in\N$ with $\Lambda\ge1$, $v+1\le2^\Lambda$, $2m\Lambda\le2^\Lambda$ and
$8K^2\scount w<2^\Lambda\gamma$, and $0<\varepsilon<1$. Then, with the constant $\Bc K$ of
\eqref{eq:cutconstants}, $\Simul L\alpha\beta w\varepsilon{\Bc K\Lambda^2\scount w/(\gamma\varepsilon^2)+1}$.
\end{proposition}

\begin{proof}
Let $s_\nu=\side L{\alpha_\nu}{\beta_\nu}$, $H_\nu(x)=\mathcal B_{s_\nu}(x)$, $H_{0,\nu}=H_\nu(w)$,
$G=\Gc K\ge1$ of \eqref{eq:cutconstants} and $e_0=\scount w$. The cut condition gives $w_{ii}=0$. If $e_0=0$, $w$ itself
works. Otherwise $L$ and its complement are nonempty, and for every $\nu$: (i)
$H_{0,\nu}\preceq4\theta e_0K^2I$, adding $w_{ij}\Dloc{s_\nu}ij\preceq2\theta(s_i^2+s_j^2)I$ over the
support; (ii) $\Dloc{s_\nu}ij\preceq(2G/(\gamma\theta))H_{0,\nu}$ for $i\ne j$, by the single-edge
bound of \cref{lem:layercount}; (iii)
$\#_{2^{j+2}\gamma\theta}(H_{0,\nu})\le2^{2\Lambda(\flp{2^{j+3}G}+1)}$, because
$H_{0,\nu}\succeq(\gamma\theta/G)J$ for the operator $J$ of \cref{lem:layercount}, whose number of
eigenvalues at most $2^{j+2}G$ is at most
$((\card L+1)(\card{L^c}+1))^{\flp{2^{j+3}G}+1}$, and $\card L+1,\card{L^c}+1\le v+1\le2^\Lambda$.
Put $B=2\Lambda(8G+1)+\Lambda+1$, $c=(2\sqrt\Lambda+1)(288BGK^2e_0/\gamma)^{1/2}$ and
$N=\clp{256c^2/\varepsilon^2}$, so that $N\ge1$ and $16c\le\varepsilon\sqrt N$.

\paragraph{Accumulated error}\label{prf:accumulation}
Let $b$ be the function of \cref{lem:deviation} for these $c$ and $N$; then $0\le b(k)\le8c/\sqrt N$
for all $k$. By strong induction on $k$: if $x\ge0$ vanishes where $w$ does, $\scount x=k$,
$x_{ij}\le2\theta e_0/k$, and $a\ge0$ satisfies $a+b(k)\le\frac12$ and
$(1-a)H_{0,\nu}\preceq H_\nu(x)\preceq(1+2a)H_{0,\nu}$ for all $\nu$, then some $x'\ge0$ vanishing
where $x$ does has $\scount{x'}\le N$ and
$(1-a-b(k))H_{0,\nu}\preceq H_\nu(x')\preceq(1+2a+2b(k))H_{0,\nu}$. For $k\le N$ take $x'=x$. For
$k>N$ the round below gives $x_1$ with $8\scount{x_1}\le5k$ and
$(1-\delta)H_\nu(x)\preceq H_\nu(x_1)\preceq(1+\delta)H_\nu(x)$, $\delta=c/\sqrt k$. Adding the
round's two inequalities, $(1\mp\delta)$ times the invariant for $x$, and $a\delta H_{0,\nu}\succeq0$,
$\delta(1-2a)H_{0,\nu}\succeq0$ gives the invariant for $x_1$ with $a+\delta$, and
$a+\delta+b(\scount{x_1})\le a+b(k)$ by \cref{lem:deviation}; the induction hypothesis and
$b(k)-\delta-b(\scount{x_1})\ge0$ conclude. With $x=w$, $a=0$ and $b(e_0)\le\varepsilon/2$ this gives
$w'$ with $(1-\varepsilon)H_{0,\nu}\preceq H_\nu(w')\preceq(1+\varepsilon)H_{0,\nu}$, that is, the
required inequalities between $\Qen{s_\nu}w\psi$ and $\Qen{s_\nu}{w'}\psi$.

\paragraph{The round}
Apply \cref{prop:round} to $x$ with $H_{0,\nu}$, $r_0=\gamma\theta$, $\omega=2\theta e_0/k$,
$\rho=2G/(\gamma\theta)$ and $\eta=(288BGK^2e_0/(\gamma k))^{1/2}$, so that
$(2\sqrt\Lambda+1)\eta=\delta$ and $\eta^2=36B\kappa_*$ with $\kappa_*=8GK^2e_0/(\gamma k)$. Its
hypotheses hold: $H_\nu(x)\succeq(1-a)H_{0,\nu}\succeq\frac12H_{0,\nu}$; (ii) on the support of
$x$; and $H_\nu(x)\preceq2H_{0,\nu}\preceq8\theta e_0K^2I$ with $8K^2e_0<2^\Lambda\gamma$. As
$K,G\ge1$, $\kappa_0=8Ge_0/(\gamma k)\le\kappa_*$ and $\kappa_j=4K^2e_0/(2^j\gamma k)\le\kappa_*/2^j$.
Take $q_j=2\Lambda(\flp{2^{j+3}G}+1)+\Lambda$. Then $q_j+1\le2^jB$, so
$(2q_j+1)9\kappa_j/\eta^2\le\frac12$, and by (iii) the term of $(\nu,j)$ in the sum of
\cref{prop:round} is at most $2^{-q_j-1}2^{2\Lambda(\flp{2^{j+3}G}+1)}=2^{-\Lambda-1}$; the sum
is at most $m\Lambda2^{-\Lambda-1}<1$. Put $k_1=\scount{x_1}$; the output satisfies $2k_1\le k$. If
$k_1=0$, then the zero diagonal and the vanishing off the support give $x_1=0$, so the required
bound $(x_1)_{ij}\le2\theta e_0/k_1$ holds under the convention $x/0=0$. Otherwise
$(x_1)_{ij}\le2x_{ij}\le4\theta e_0/k\le2\theta e_0/k_1$.

\paragraph{The count}
$\scount{w'}\le N<256c^2/\varepsilon^2+1$, and $(2\sqrt\Lambda+1)^2\le9\Lambda$,
$B\le\Lambda(16G+4)$ and $256\cdot9\cdot288=663552$ give
$256c^2/\varepsilon^2\le\Bc K\Lambda^2e_0/(\gamma\varepsilon^2)$.
\end{proof}

On a block whose sites form a subset $V$ of a larger site set the estimate reads as follows.

\begin{lemma}\label{lem:blockcost}
Let $K\ge1$, $m,n\in\N$, $\alpha,\beta\colon\nset m\to[1,K]$, $L,V\subseteq\nset n$ and $w\ge0$
with $i\in L\cap V$, $j\in V\setminus L$ whenever $w_{ij}\ne0$. Let $\theta>0$ with
$w_{ij}\in\{0\}\cup[\theta,2\theta]$, let $w$ have gap $\gamma>0$ on $V$, let $\Lambda\ge1$ be an
integer with $\card V+1\le2^\Lambda$, $2m\Lambda\le2^\Lambda$ and $8K^2\scount w<2^\Lambda\gamma$,
and $0<\varepsilon<1$. Then $\Simul L\alpha\beta w\varepsilon t$ with
$t=\Bc K\Lambda^2\scount w/(\gamma\varepsilon^2)+1$.
\end{lemma}

\begin{proof}
Pulled back along the increasing enumeration of $V$, $w$ keeps its sign, its cut, its entry bounds
and $\scount w$, and has graph gap $\gamma$. Apply \cref{prop:signedblock} to the pulled-back weight
and push its output forward. For a weight supported in $V\times V$, the form $\Qen rw\psi$ is the sum,
over the configurations outside $V$, of the forms of the pulled-back weight at the slices of $\psi$
with that configuration outside $V$; so the two sandwiches transfer, and the support count is preserved.
\end{proof}

\section{Arbitrary weights and reconstruction}\label{sec:weights}


One dyadic weight class on a cut costs $\ell^6$ per active site (\pref{prf:cutcost}).
For arbitrary weights, light pairs are moved to representatives of heavy components (\cref{lem:move}),
sparsified on the quotient and lifted back (\cref{prop:allweights}). For Quantum Cut, Basu, Brakensiek,
Kothari and Putterman \cite[Lemma~8.7, p.~28]{BBKP} replace the weights between distinct components of a
heavy graph by weights of equal total between each pair of components, with relative error
$\eta+n^3/(\eta\lambda)$.

We use gaps as in \cref{sec:spectrum} and $\den s\psi ij$, $\Qen sw\psi$ as in \cref{def:exchange}. In the
graph $\Gamma_\tau(w)$ on $\nset n$, $x\ne y$ are adjacent if $\tau\le w_{xy}$ or $\tau\le w_{yx}$.

\paragraph{The explicit block cost}\label{prf:cutcost}
Proof of \cref{thm:cuts}(b)(2). Let $I=\nlog\flp R$ and, for $i\le I$, let $E_i$ consist of the pairs with
$w_{xy}\ne0$ and $\nlog\flp{w_{xy}/\theta}=i$; they partition the support, $2^i\theta\le w_{xy}<2^{i+1}\theta$ on
$E_i$, and $E_i$ is loopless in $\Vs w$. By \cref{lem:blocks} $E_i$ is a disjoint
union of expanding blocks $(V_b,E_b)$ with $\sum_b\card{V_b}\le\nlog(2\card{E_i})\card{\Vs w}\le3\ell\card{\Vs w}$,
and by \cref{lem:gap} with $\varphi=1/(16\ell)$ and $\delta=\card{E_b}/(16\card{V_b}\ell)$ the restriction $w_b$
of $w$ to $E_b$ has gap $\gamma_b=\card{E_b}/(8192\card{V_b}\ell^3)$ on $V_b$. Let $N_0=\clp{65536K^2}(2n)^4$, $p=\nlog N_0+1$, $q=\nlog(2m)+2$, $\Lambda=2(p+q)$. Then $\Lambda\ge1$,
$n+1\le N_0<2^\Lambda$, $2m\Lambda\le2^\Lambda$ (as $2m<2^q$, $2(p+q)\le2^{p+q}$),
$65536K^2n\ell^3\le\clp{65536K^2}n(2n)^3<2^\Lambda$, and $\Lambda\le\Tc Km\ell$, with $\Tc Km$ of \eqref{eq:cutconstants}, as
$\nlog N_0\le\log_2\clp{65536K^2}+4\ell/\ln2$ and $\ell\ge1$. The fourth bound and $\card{V_b}\le n$ give
$8K^2\scount{w_b}<2^\Lambda\gamma_b$, so \cref{lem:blockcost} yields an output of size at
most $\Bc K\Lambda^2\card{E_b}/(\gamma_b\varepsilon^2)+1\le(8192\Bc K\Tc Km^2+1)\card{V_b}\ell^5/\varepsilon^2$. The
sandwiches add, $\Qen rw\psi$ being linear in $w$, and the sum of the sizes is at most
$3(8192\Bc K\Tc Km^2+1)(I+1)\card{\Vs w}\ell^6/\varepsilon^2=\Dc Km\card{\Vs w}\ell^6(I+1)/\varepsilon^2$.

\begin{lemma}\label{lem:move}
Let $n\in\N$, $K\in\R$ and $x,x',y,y'\in\nset n$.
\begin{enumerate}[label=(\alph*)]
\item If $K\ge1$, $s\in[1,K]^n$, $w_{ij}\ge0$ and $w_{ii}=0$ for all $i,j$, $\tau>0$ and $x,y$ are connected in
$\Gamma_\tau(w)$, then $\den s\psi xy\le(2\Gc Kn/\tau)\Qen sw\psi$ for all $\psi\colon\Bits n\to\C$.
\item If $L\subseteq\nset n$, $1\le\alpha,\beta\le K$, $s=\side L\alpha\beta$, $x,x'\in L$ and $y,y'\notin L$, then
for all $\psi\colon\Bits n\to\C$
\[
\sqrt{\den s\psi{x'}{y'}}\le\sqrt{\den s\psi xy}+\sqrt{16K^2\bigl(\den s\psi x{x'}+\den s\psi y{y'}\bigr)},
\]
and if moreover $0<\zeta\le1$ and $\den s\psi x{x'},\den s\psi y{y'}\le D$, then
$\den s\psi{x'}{y'}\le(1+\zeta)\den s\psi xy+64K^2D/\zeta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $x\ne y$ a simple path in $\Gamma_\tau(w)$ has fewer than $n$ edges, each with an entry at least
$\tau$, so $(f_x-f_y)^2\le(2n/\tau)\sum_{i,j}w_{ij}(f_i-f_j)^2$ for all $f$. The comparison with
constant $\Gc K$ for fields in $[1,K]^n$ (\pref{prf:interpolation}), applied to the edge $\{x,y\}$
against the symmetrised right side, gives the claim, both sides being doubled by symmetry. (b) Exchanging
$x,x'$ and $y,y'$ preserves $s$, and $\chi\mapsto\den s\chi xy^{1/2}$ is a seminorm. For $\psi'$ the state
with $x,x'$ exchanged, $\den s\chi xy\le4K^2\nrm\chi^2$ and
$\nrm{\psi'-\psi}^2=2\den1\psi x{x'}\le2\den s\psi x{x'}$, as $s_x=s_{x'}\ge1$; likewise at $y,y'$. The
triangle inequality through the two exchanges and $(u+t)^2\le2(u^2+t^2)$ give the first bound. Then
$\sqrt b\le\sqrt a+\Delta$ with $\Delta^2\le F=32K^2D$ implies
$b\le(1+\zeta)a+(1+1/\zeta)\Delta^2\le(1+\zeta)a+2F/\zeta$.
\end{proof}

For a graph $G$ on $\nset n$ and $w\in\R^{\nset n\times\nset n}$ let $c_G(w)$ be the number of components of $G$
containing a point $x$ for which some $y$ not connected to $x$ in $G$ has $w_{xy}\ne0$ or $w_{yx}\ne0$.

\begin{proposition}\label{prop:allweights}
Under the hypotheses of \cref{thm:cuts}(b), $\Cc Km>0$ and
$\Simul L\alpha\beta w\varepsilon{\Cc Kmn\ell^7/\varepsilon^2}$ holds.
\end{proposition}

\begin{proof}\leavevmode
\paragraph{One class}\label{prf:class}
Let $K\ge1$, $\alpha,\beta\colon\nset m\to[1,K]$, $\nu_0\in\nset m$, $n\ge2$, $L\subseteq\nset n$, $G$ a graph on
$\nset n$ and $D_\nu(\psi)$ with $\den r\psi xy\le D_\nu(\psi)$ whenever $x,y$ are connected in $G$, where
$r=\side L{\alpha_\nu}{\beta_\nu}$. Let $w\ge0$ be carried by the cut $L$, $\theta>0$, $\theta\le w_{ij}$ whenever
$w_{ij}\ne0$, $w_{ij}\le t$ for all $i,j$, $n^2t\le R\theta$ and $0<\varepsilon<1$. Then some $w'\ge0$ vanishing
where $w$ does has $\scount{w'}\le\Dc Km\cdot2c_G(w)\ell^6(\nlog\flp R+1)/(\varepsilon/10)^2$ and, for all
$\nu,\psi$, $\Qen r{w'}\psi$ lies between $(1\mp\frac\varepsilon4)\Qen rw\psi\mp30000K^2n^2tD_\nu(\psi)/\varepsilon$.

Call $e$ with $w_e\ne0$ external if its entries are not connected in $G$. Let $\rho(x)$ be the least point on the
side of $x$ connected to $x$ in $G$, $\pi(e)=(\rho(e_1),\rho(e_2))$, and $\bar w$ the sum of the external weights
over the fibres of $\pi$. Then $\bar w$ is carried by the cut with nonzero entries in
$[\theta,\sum_ew_e]\subseteq[\theta,R\theta]$ (so $R\ge1$ if $\bar w\ne0$; for $\bar w=0$ take $w'=0$), and $\card{\Vs{\bar w}}\le2c_G(w)$, one representative per side
and touched component. The estimate of \pref{prf:cutcost} at error $\varepsilon/10$ gives $\bar w'$ of the stated size; lifting
each pair of its support to one external preimage gives $w'$ with $\scount{w'}\le\scount{\bar w'}$. Fix
$\nu,\psi$; write $d_e=\den r\psi{e_1}{e_2}$, $D=D_\nu(\psi)$, $T=n^2t$, $\zeta=\varepsilon/100$,
$E=64K^2D/\zeta$. By \cref{lem:move}(b), $d_{\pi(e)}\le(1+\zeta)d_e+E$ and $d_e\le(1+\zeta)d_{\pi(e)}+E$. Split
$Q=\Qen rw\psi=Q_e+Q_i$ over external and internal pairs, so $0\le Q_i\le TD$; then $\bar Q=\Qen r{\bar w}\psi$
has $\bar Q\le(1+\zeta)Q_e+TE$ and $Q_e\le(1+\zeta)\bar Q+TE$. The state supported on the bit string with ones
exactly on $L$ has energy $\alpha_\nu^2$ on every pair of the cut, so its form is $\alpha_\nu^2\sum v$ for $v$
carried by the cut, and the field $\nu_0$ gives $\sum\bar w'\le(1+\varepsilon/10)\sum\bar w\le2T$. Hence
$Q'=\Qen r{w'}\psi$ and $\bar Q'=\Qen r{\bar w'}\psi$ satisfy $Q'\le(1+\zeta)\bar Q'+2TE$ and
$\bar Q'\le(1+\zeta)Q'+2TE$, and $\abs{\bar Q'-\bar Q}\le\frac\varepsilon{10}\bar Q$. With
$(1-\frac\varepsilon4)(1+\zeta)^2\le1-\frac\varepsilon{10}$, $(1+\zeta)^2(1+\frac\varepsilon{10})\le1+\frac\varepsilon4$
and $(1+\zeta)(1+\frac\varepsilon{10})\le2$ these put $Q'$ between $(1\mp\frac\varepsilon4)Q\mp T(D+4E)$, and
$T(D+4E)=TD(1+25600K^2/\varepsilon)\le30000K^2TD/\varepsilon$.

\paragraph{Counting components}\label{prf:components}
Let $G\le G'$ be graphs on $\nset n$ and $X$ a set each of whose points $x$ has some $y$ connected to $x$ in $G'$
but not in $G$, and let $c(\cdot)$ count components. Then $2c(G')+b\le2c(G)$, where $b$ is the number of components
of $G$ meeting $X$: if a component of $G'$ contains $a$ components of $G$, $b'$ of them meeting $X$, then $a\ge2$
when $b'\ge1$ (the components of $x$ and $y$), so $2+b'\le2a$ in all cases. Along graphs $G_0\le G_1\le\dots$ with
sets $X_k$ of this kind, telescoping gives $\sum_{k<N}b_k\le2c(G_0)\le2n$; when only every second graph is compared,
$b_i+2c_{i+2}\le2c_i$ summed over both parities gives $\sum_{i<N}b_i\le2c_0+2c_1\le4n$.

\paragraph{Assembly}
If $m=0$, $v=0$ works; if $\varepsilon n<1$ or $w=0$, $v=w$ works, as
$\scount w\le n^2<\varepsilon^{-2}\le\Cc Kmn\ell^7/\varepsilon^2$ when $\varepsilon n<1$. Otherwise let $W$ be the
largest entry, $A=\Ac K$ of \eqref{eq:cutconstants}, $\kappa=1/(4An^7)$, give each nonzero entry $x$ the least $j$ with $\kappa^{j+1}W<x$, so
$x\le\kappa^jW$, and let $w^{(j)}$ be class $j$ of $w$. Apply \pref{prf:class} to $w^{(j)}$ with
$G_j=\Gamma_{\tau_j}(w)$, $\tau_j=\kappa^jW/\kappa$ (so $\tau_0=W/\kappa>W$ and $\tau_{j+2}=\kappa^{j+1}W$), $D_\nu(\psi)=(2\Gc Kn/\tau_j)\Qen rw\psi$ from \cref{lem:move}(a) ($w_{ii}=0$ on a cut),
$\theta=\kappa^{j+1}W$, $t=\kappa^jW$, $R=4An^9$ (so $n^2t=R\theta$), $\nu_0=0$, and add the outputs. As
$G_j\le G_{j+2}$ and each external endpoint of class $j$ is adjacent in $G_{j+2}$ to its partner (the entry exceeds
$\tau_{j+2}$), \pref{prf:components} gives $\sum_jc_{G_j}(w^{(j)})\le4n$, so the size is at most
$800\Dc Km(\nlog\flp R+1)n\ell^6/\varepsilon^2\le(\Cc Km-1)n\ell^7/\varepsilon^2$, using
$\nlog\flp{4An^9}+1\le\ln(4An^9)/\ln2+1\le((\ln(4A)+9)/\ln2+1)\ell$. A nonempty class has additive error
$30000K^2n^2\kappa^jW\cdot2\Gc Kn\kappa\,\Qen rw\psi/(\kappa^jW\varepsilon)=An^3\kappa\,\Qen rw\psi/\varepsilon$; at most
$n^2$ classes are nonempty, so the errors sum to at most
$An^5\kappa\,\Qen rw\psi/\varepsilon=\Qen rw\psi/(4n^2\varepsilon)\le\frac\varepsilon4\Qen rw\psi$, and with the relative
errors $\frac\varepsilon4$ over the partition of $w$ the sandwich holds with $\frac\varepsilon2$.
\end{proof}


\paragraph{Return to the interaction}\label{prf:return}
Proof of \cref{thm:cuts}(a). The excluded forms include $\vmv p\otimes0=0$, so $M\ne0$ and
\cref{prop:entangled}(b) gives $M=\sum_{\nu\in\nset m}u_\nu u_\nu^*$. Choose $U_\nu,V_\nu,a_\nu,b_\nu$ by
the second conclusion of \cref{lem:frames}(a), put $\mu_\nu=\min(a_\nu,b_\nu)$, $\alpha_\nu=a_\nu/\mu_\nu$,
$\beta_\nu=b_\nu/\mu_\nu$ and $K=1+\sum_\nu(\alpha_\nu+\beta_\nu)$, so $\alpha_\nu,\beta_\nu\in[1,K]$;
then $C=\Cc Km>0$ and $D=\Dc Km>0$ are fixed before $n,\varepsilon,w$. By \cref{lem:frames}(b), an
output of \cref{thm:cuts}(b) for these fields and some $x\ge0$ carried by a cut is an
$\varepsilon$-sparsifier of $x$. For $x=w$ this gives (a)(1) and the cut clause of (a)(2), and every
such $x$ with nonzero entries in $[\theta,R\theta]$ has a sparsifier with at most
$Dn\ell^6q/\varepsilon^2$ nonzero entries, as $\card{\Vs x}\le n$. In general let $\lambda=\nlog n+1$,
so $n\le2^\lambda$, and for $t<\lambda$, $\delta\in\{0,1\}$ let $w^{t,\delta}$ keep the entries
$w_{ij}$, $i\ne j$, for which $t$ is the first binary position where $i,j$ differ and bit $t$ of $i$
is $\delta$, and vanish elsewhere (Basu, Brakensiek and Putterman partition every $r$-local
Hamiltonian on $n$ qubits into $O_r(\log n)$ $r$-partite pieces \cite[Proposition~2.3]{BBP}). Each piece is carried by the cut
$\{i:\text{bit }t\text{ of }i=\delta\}$ and inherits the ratio bounds, and
$\hamB Mw=\sum_{t,\delta}\hamB M{w^{t,\delta}}$; so the sum of sparsifiers of the $2\lambda$ pieces is
an $\varepsilon$-sparsifier of $w$ with at most $\lambda\cdot2\cdot Dn\ell^6q/\varepsilon^2$ nonzero
entries. If $M$ is moreover not positive definite, let $w\ge0$ be arbitrary; since diagonal entries
affect neither the Hamiltonian nor the support count, replace $w$ by its zero-diagonal part. The same
splitting, (b)(1) and $\lambda\le2\ell$ give $\Sp Mn\varepsilon\le4\Cc Kmn\ell^8/\varepsilon^2$ for
$n\ge2$, $0<\varepsilon<1$: the upper bound of \cref{thm:orders}(d).

For $K\ge1$ and $m\in\N$ the following values of the constants of \cref{thm:cuts}(b) and of the
statements leading to it suffice:
\begin{equation}\label{eq:cutconstants}
\begin{aligned}
\Gc K&=164\,(9/4)^{\clp{64K^6\ln K}}, & \Ac K&=60000K^2\Gc K,\\
\Bc K&=663552\,(16\Gc K+4)\,\Gc K\,K^2, & \Tc Km&=2\Bigl(\frac{\ln\clp{65536K^2}}{\ln2}+1+\bigl(\nlog(2m)+2\bigr)\Bigr)+\frac8{\ln2},\\
\Dc Km&=3\bigl(8192\,\Bc K\,\Tc Km^2+1\bigr), & \Cc Km&=800\,\Dc Km\Bigl(\frac{\ln(4\Ac K)+9}{\ln2}+1\Bigr)+1.
\end{aligned}
\end{equation}

Proof of \cref{thm:classification}(e). The upper bounds follow the same route in the subset form, with
the bands of the exchange operator sampled by the matrix Chernoff inequality in place of the signing
of \cref{sec:sign}; the lower bound is the singular case of \cref{prop:matching}.

\paragraph{Bounded ratios}\label{prf:ratios}
Proof of \cref{thm:cuts}(a)(3). Let $D$ be as in (a)(2). For the first bound, the general clause of
(a)(2) and $\nlog n+1\le2\ell$ give $C_R=4D(\nlog\flp R+1)$; the cut clause of (a)(2) at $\theta=R=1$
gives the second bound with $D'=D$.

\section{Open problems}\label{sec:open}

Let $M\succeq0$ be a nonzero two-qubit matrix that is neither positive definite nor of the form
$P\otimes B$ or $B\otimes P$ with $P,B\succeq0$ of order two and $\rank P=1$. Is there a real $C$ such
that $\Sp{M}{n}{\varepsilon}\le Cn/\varepsilon^2$ for all $n\ge2$ and $0<\varepsilon<1$? By
\cref{thm:orders}(d) there is $C_M>0$ with
$\fl{n/2}\le\Nr Mn\le\Sp Mn\varepsilon\le C_Mn\ln^8(2n)/\varepsilon^2$ for all $n\ge2$ and
$0<\varepsilon<1$.

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. The declarations come from two batches of \cite{clarelab2026math}, batch
\texttt{B0156} at commit \href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}
and batch \texttt{B0173} at commit \href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}},
and from two Lake projects of \cite{li2026math}: \texttt{papers/P0057/lean}, which requires Mathlib
and batch \texttt{B0156}, and \texttt{papers/P0057/lean-exact}, which requires Mathlib and batch
\texttt{B0173}. The prefix of each path names the batch or project in which the file lies. The
objects of \cref{def:local} in the subset form and the results that use them are declarations of
batch \texttt{B0156}, those in the bit-string form and the results that use them are declarations of
batch \texttt{B0173}, and a row whose result uses both forms lists files of both. For
\cref{thm:classification,thm:biased} and \cref{thm:weighted}(f),(g) the restatements are declarations
of \texttt{papers/P0057/lean}, for \cref{thm:classification,lem:isolating,thm:weighted,thm:cuts,lem:energy} those of
\texttt{papers/P0057/lean-exact}, and for the other statements that are not results of the batches
they are declarations of the project named in their row.

A path such as \texttt{B0156/Statements/Main.lean} denotes the file
\path{batches/B0156/B0156/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag \texttt{B0156}, and the names in it are relative to the namespace
\texttt{B0156}. A path such as \texttt{B0173/Statements/Main.lean} denotes the file
\path{batches/B0173/B0173/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the tag \texttt{B0173}, and the names in it are relative to the namespace
\texttt{B0173}. Batch \texttt{B0173} contains, in its directories \texttt{batches/B0173/B0118} and
\texttt{batches/B0173/B0167}, unchanged copies of those files of batches \texttt{B0118} and
\texttt{B0167} of \cite{clarelab2026math} that its files import directly or indirectly; a path such
as \texttt{B0118/Statements/Main.lean} or \texttt{B0167/Reduction/KronReduction.lean} denotes the
file \path{batches/B0173/B0118/Statements/Main.lean} or
\path{batches/B0173/B0167/Reduction/KronReduction.lean} at commit \href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, and
the names in it are relative to the namespace \texttt{B0118} or \texttt{B0167}. A path such as \texttt{P0057/Theorems.lean} denotes the file \path{papers/P0057/lean/P0057/Theorems.lean}
of \cite{li2026math}, and the names in it are relative to the namespace \texttt{P0057}. A path such
as \texttt{P0057Exact/Theorems.lean} denotes the file
\path{papers/P0057/lean-exact/P0057Exact/Theorems.lean} of \cite{li2026math}, and the names in it
are relative to the namespace \texttt{P0057Exact}.

\input{leanmap}

\end{document}